\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{result}[theorem]{Result}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\setlist[enumerate,1]{label=\textup{(\arabic*)},leftmargin=*,itemsep=2pt,topsep=3pt}
\setlist[itemize,1]{leftmargin=*,itemsep=2pt,topsep=3pt}

\newcommand{\C}{\mathbb{C}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Om}{\Omega}
\newcommand{\eps}{\varepsilon}
\newcommand{\kob}{\mathsf{k}}
\newcommand{\dOm}{\delta_{\Om}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\Lev}{\mathcal{L}}
\newcommand{\HT}{\mathcal{T}}
\newcommand{\dA}{\,dA}
\newcommand{\dl}{\,|dz|}
\newcommand{\avg}{\mathop{\mathrm{avg}}\limits}
\newcommand{\cB}{\overline{B}}
\newcommand{\cD}{\overline{\D}}
\newcommand{\Fq}{\mathcal{F}_q}

\title[Kobayashi completeness in dimension two]{Kobayashi completeness of smoothly bounded pseudoconvex domains in dimension two}
\author{Amar Deep Sarkar}
\address{ADS: Department of Mathematics, Indian Institute of Technology Bhubaneswar, Argul -- 752050, India}
\email{amar@iitbbs.ac.in}

\begin{document}
\begin{abstract}
We show that every bounded pseudoconvex domain in $\C^2$ with $C^\infty$-smooth boundary is complete with respect to the Kobayashi distance. This is a consequence of a local result: if the boundary of a bounded domain in $\C^2$ is $C^\infty$-smooth and pseudoconvex near a boundary point, then no Cauchy sequence for the Kobayashi distance converges to that point. For bounded pseudoconvex domains in $\C^2$ with $C^\infty$-smooth boundary, we also obtain a lower bound for the Kobayashi distance from a fixed point, and a lower bound for the Kobayashi--Royden metric in the directions that are not almost tangential, both in terms of the distance to the boundary.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Statement of results}
Let $\Om\subset\C^n$ be a bounded domain and let $\kob_\Om$ denote the Kobayashi distance on $\Om$. We say that $\Om$ is \emph{Kobayashi complete} if $(\Om,\kob_\Om)$ is a Cauchy-complete metric space. In this case, by the Hopf--Rinow theorem \cite[Chapter~I, Proposition~3.7]{BH}, the closed $\kob_\Om$-balls are compact and any two points of $\Om$ are joined by a $\kob_\Om$-geodesic. This is the reason why completeness is a standing assumption in many results on the geometry of $\kob_\Om$. For $n\ge2$ it is difficult to determine whether a given domain is Kobayashi complete. A Kobayashi complete domain is taut \cite[Corollary, p.~136]{Roy}, and a taut domain in $\C^n$ is pseudoconvex \cite[Theorem~F]{Wu}. On the other hand, a bounded taut domain need not be Kobayashi complete. Jarnicki and Pflug \cite{JP91} constructed, for each $n\ge3$, a bounded balanced domain of holomorphy in $\C^n$ with continuous Minkowski function that is not Kobayashi complete, and Edigarian \cite{Edi1} constructed such a domain in $\C^2$. Masanta \cite[Theorem~1.1]{Mas} constructed bounded taut visibility domains that are not Kobayashi complete. The boundaries of these domains are not smooth. Whether every bounded pseudoconvex domain with smooth boundary is Kobayashi complete is Problem~7.5.1 in the problem list \cite{BFGK}; see also the discussion in \cite[Section~1]{PZ}.

We recall what is known about this problem. Graham's estimates \cite{Gra} for the Kobayashi--Royden metric imply that every bounded strongly pseudoconvex domain is Kobayashi complete. Bedford and Forn{\ae}ss \cite{BF} constructed holomorphic peak functions at the boundary points of finite type of smoothly bounded pseudoconvex domains in $\C^2$. Hence, a bounded pseudoconvex domain in $\C^2$ with smooth boundary of finite type is complete for the Carath\'eodory distance, and therefore for the Kobayashi distance. Precise estimates for the invariant metrics of these domains are due to Catlin \cite{Cat}. In $\C^n$, $n\ge3$, lower bounds of the form $c\,\dOm^{-\eps}|X|$ for the Kobayashi--Royden metric were proved by Diederich and Forn{\ae}ss \cite[Theorem~4]{DF} when the boundary is real-analytic and by Cho \cite{Cho} when it is smooth of finite type; here, $\dOm$ denotes the Euclidean distance to $\partial\Om$. Khanh \cite[Theorem~1.2]{Kha} obtained lower bounds near certain points of infinite type. Since $t\mapsto t^{-\eps}$, $0<\eps<1$, is integrable at the origin, such a bound alone does not give completeness. Recently, Edigarian proved that every bounded pseudoconvex domain in $\C^n$ with $C^\infty$-smooth boundary of finite D'Angelo type is Kobayashi complete \cite[Theorem~1.1]{Edi2}. In the same article he showed that the problem has a negative answer in $\C^3$: there is a smooth plurisubharmonic function $\varrho$ on $\C^2$ such that $\{(s,t,w)\in\C^3:|w|^2+\varrho(s,t)<1\}$ is a bounded domain with $C^\infty$-smooth boundary that is not Kobayashi complete \cite[Theorem~1.3]{Edi2}. This leaves the domains in $\C^2$ with boundary points of infinite type. Now we present our first main result, which shows that in dimension two the answer is affirmative.

\begin{theorem}\label{thm:main}
Let $\Om\subset\C^2$ be a bounded pseudoconvex domain with $C^\infty$-smooth boundary. Then $\Om$ is Kobayashi complete.
\end{theorem}

\begin{remark}\label{rem:compact}
No condition on the type of the boundary points is imposed, and $\partial\Om$ may contain analytic discs. Kim \cite{Kim} gave a condition on the Kobayashi metric near a boundary point $p$ that is necessary for the compactness of the $\overline\partial$-Neumann operator, under the assumption that the domain is Kobayashi complete near $p$. By Theorem~\ref{thm:main}, this assumption is satisfied for all smoothly bounded pseudoconvex domains in $\C^2$.
\end{remark}

One may ask whether the regularity of the $\overline\partial$-Neumann operator $N_1$ of a smoothly bounded pseudoconvex domain $\Om\subset\C^n$ implies that $\Om$ is Kobayashi complete. If a subelliptic estimate holds near each boundary point, then $\partial\Om$ is of finite type by a theorem of Catlin \cite{Cat83}, and $\Om$ is Kobayashi complete by \cite[Theorem~1.1]{Edi2}. If $N_1$ is only assumed to be compact, then the answer depends on the dimension. For $n=2$ it is affirmative by Theorem~\ref{thm:main}; the compactness of $N_1$ is not even used. For $n=3$ the answer is negative, by the following consequence of Edigarian's example.

\begin{proposition}\label{prop:C3}
There exists a bounded pseudoconvex domain in $\C^3$ with $C^\infty$-smooth boundary that is not Kobayashi complete and whose $\overline\partial$-Neumann operator $N_1$ is compact.
\end{proposition}

Theorem~\ref{thm:main} follows from a local result. Let $\Om\subset\C^2$ be a bounded domain and let $p\in\partial\Om$. We say that $\partial\Om$ is \emph{$C^\infty$-smooth and pseudoconvex near $p$} if there exist a neighborhood $U$ of $p$ and a real-valued function $\rho\in C^\infty(U)$ such that $d\rho\ne0$ on $U$, $\Om\cap U=\{\rho<0\}$, and the Levi form of $\rho$ at each point of $\partial\Om\cap U$ is nonnegative on the complex tangent space.

\begin{theorem}\label{thm:local}
Let $\Om\subset\C^2$ be a bounded domain and let $p\in\partial\Om$. Suppose that $\partial\Om$ is $C^\infty$-smooth and pseudoconvex near $p$. Then there is no $\kob_\Om$-Cauchy sequence in $\Om$ that converges to $p$.
\end{theorem}

\begin{remark}
In the terminology of Nikolov and Pflug \cite{NP}, the conclusion says that $p$ is a $\kob'$-point of $\Om$. Nothing is assumed about $\partial\Om$ away from $p$; in particular, $\Om$ need not be pseudoconvex.
\end{remark}

Let $\kappa_\Om$ denote the Kobayashi--Royden metric of $\Om$, normalized by $\kappa_\D(0;1)=1$. Theorem~\ref{thm:local} is a consequence of the following estimate for $\kappa_\Om$.

\begin{theorem}\label{thm:metric}
Let $\Om\subset\C^2$ be a bounded domain and let $p\in\partial\Om$. Suppose that $\partial\Om$ is $C^\infty$-smooth and pseudoconvex near $p$. Then there exist a neighborhood $U$ of $p$, a function $h:U\cap\Om\to(0,e^{-2})$ of class $C^1$ and a constant $C\ge1$ such that the following hold for every $q\in U\cap\Om$ and every $X\in\C^2$:
\begin{enumerate}
\item\label{it:hsize} $C^{-1}h(q)\le\dOm(q)\le C\,h(q)\log(e/h(q))$;
\item\label{it:hder} $|dh_q(X)|\le C\,h(q)\,\log(e/h(q))\,\bigl(\log\log(e/h(q))\bigr)^{1/2}\,\kappa_\Om(q;X)$.
\end{enumerate}
\end{theorem}

\begin{remark}\label{rem:FL}
Edigarian \cite[Proposition~2.1]{Edi2} proved that $\Om$ is Kobayashi complete whenever it admits a defining function $r$ with $|dr_q(X)|\lesssim|r(q)|\log(A/|r(q)|)\,\kappa_\Om(q;X)$ near $\partial\Om$; compare with Theorem~\ref{thm:metric}\ref{it:hder}. For domains with points of infinite type one cannot expect to bound the derivative of $\dOm$ by $\dOm\,\kappa_\Om$ in all directions. In fact, given a sequence $a_\nu\to\infty$, Forn{\ae}ss and Lee \cite[Proposition~2]{FL} constructed a smoothly bounded pseudoconvex domain in $\C^2$, a boundary point $P$ with unit outward normal $n$, a sequence $\delta_\nu\to0$ and vectors $X_\nu$ with $\langle X_\nu,n\rangle=1$ such that $\kappa_\Om(P-\delta_\nu n;X_\nu)\le1/(a_\nu\delta_\nu)$. This is one reason for working with the function $h$, which depends on the Levi form of $\partial\Om$ near the point $q$ and not only on $\dOm(q)$.
\end{remark}

As a consequence of Theorem~\ref{thm:metric}, we obtain a lower bound for the Kobayashi distance.

\begin{corollary}\label{cor:distance}
Let $\Om\subset\C^2$ be a bounded pseudoconvex domain with $C^\infty$-smooth boundary and let $o\in\Om$. Then there exists a constant $C\ge1$ such that
\[
 \kob_\Om(o,q)\ge\frac1C\Bigl(\log\log\frac1{\dOm(q)}\Bigr)^{1/2}-C
\]
for every $q\in\Om$ with $\dOm(q)<e^{-e}$.
\end{corollary}

Our next result is about the directions that are not almost tangential. Let $\Om$ be a bounded domain with $C^\infty$-smooth boundary. There exists $\delta_1>0$ such that each $q\in\Om$ with $\dOm(q)<\delta_1$ has a unique nearest point in $\partial\Om$; let $n(q)$ denote the unit outward normal to $\partial\Om$ at this point, regarded as a vector in $\C^2$. For bounded strongly pseudoconvex domains, the metric $\kappa_\Om(q;n(q))$ is comparable to $1/\dOm(q)$ by the work of Graham \cite{Gra}, and the same is true for smoothly bounded pseudoconvex domains of finite type in $\C^2$ by the work of Catlin \cite{Cat}. Without any condition on the type, Fu (see \cite{Fu} and \cite[Theorem~2]{PZ}) proved that
\[
 \kappa_\Om(q;X)\ge c\,\frac{|\langle X,n(q)\rangle|}{\dOm(q)^{2/3}}
\]
for bounded pseudoconvex domains in $\C^n$ with $C^3$-smooth boundary. In dimension two the exponent can be replaced by $1$, up to logarithmic factors.

\begin{theorem}\label{thm:normal}
Let $\Om\subset\C^2$ be a bounded pseudoconvex domain with $C^\infty$-smooth boundary and let $M\ge1$. Then there exist constants $c>0$ and $\delta_0\in(0,e^{-e})$ such that
\[
 \kappa_\Om(q;X)\ge\frac{c\,|X|}{\dOm(q)\,\log\bigl(1/\dOm(q)\bigr)\,\bigl(\log\log(1/\dOm(q))\bigr)^{1/2}}
\]
for every $q\in\Om$ with $\dOm(q)<\delta_0$ and every $X\in\C^2$ with $|X|\le M|\langle X,n(q)\rangle|$.
\end{theorem}

\begin{remark}\label{rem:PZ}
Theorem~\ref{thm:normal} is not true in $\C^3$. Forn{\ae}ss and Lee \cite{FL} constructed a smoothly bounded pseudoconvex domain in $\C^3$ for which $\kappa_\Om(q;n(q))$ is not bounded below by $c/\dOm(q)$. Pflug and Zwonek \cite[Theorem~3]{PZ} showed that, for every $\alpha>0$, there are a bounded pseudoconvex domain $\Om\subset\C^3$ with $C^\infty$-smooth boundary, a point $P\in\partial\Om$ with unit outward normal $n$ and a sequence $\delta_\nu\to0$ such that $\kappa_\Om(P-\delta_\nu n;n)\le1/(\delta_\nu(\log(1/\delta_\nu))^{\alpha})$. With $\alpha=2$ this contradicts the conclusion of Theorem~\ref{thm:normal}. The condition $|X|\le M|\langle X,n(q)\rangle|$ excludes the almost tangential vectors in the example of Forn{\ae}ss and Lee described in Remark~\ref{rem:FL}.
\end{remark}

\subsection{Outline of the proof}\label{ss:outline}
Near $p$ we write $\partial\Om$ as a graph $\re w=F(z,\im w)$, with $\Om$ on the side $\re w<F(z,\im w)$. Let $q=(a,u+iv)\in\Om$ be close to $p$. For each small $R>0$ there is a holomorphic function $P_R$ on the disc $B(a,R)$, continuous up to the circle, whose graph is attached to $\partial\Om$ along the circle and for which $\im P_R(a)=v$. To find $P_R$, we solve the equation introduced by Bishop \cite{Bis}; see also Hill and Taiani \cite{HT}. Graphs of this kind were used by Bedford and Gaveau \cite{BG} to describe envelopes of holomorphy of $2$-spheres in $\C^2$. By pseudoconvexity the graph of $P_R$ lies below $\partial\Om$, and the vertical gap $g_R\ge0$ between the two is controlled by the integral $m_R$ of the Levi form over the disc.

As $R$ increases from $0$, the height $\re P_R(a)$ of the center of the graph decreases, at a rate comparable to $m_R/R$. We choose $R=r(q)$ such that the point $q$ lies below the center of the graph by an amount $h(q)$ that is equal to $m_R$, up to a modification that is needed only when $m_R$ vanishes. This defines the function $h$. Its derivative at $q$ is bounded by the component of $X$ transverse to the graph, plus $h/r$ times the component of $X$ in the $z$-direction. Hence, for a holomorphic disc $f=(Z,W):\D\to\Om$ with $f(0)=q$, we have to bound $|Z'(0)|/r$ and $|W'(0)-P_r'(a)Z'(0)|/h$.

For this we use, for suitable radii $R$, two nonnegative subharmonic functions on $\D$. The first measures how far $W$ lies above the attached graph over $B(a,R)$ and is extended by zero to the set where $Z\notin B(a,R)$; the second is $\log^+(|Z-a|/R)$. Their product is zero. In this situation the monotonicity formula of Alt, Caffarelli and Friedman \cite{ACF} bounds the product of their maxima over a disc of radius $t$ by $t^2$ times quantities that we can control. When $R\ge\Lambda r$ for a suitable constant $\Lambda$, the point $q$ lies above the center of the graph, the first function is positive at the origin, and the estimate bounds $|Z-a|$. Here we need an average over $R$, since for an individual radius the mass $m_R$ need not be controlled by the height of $q$ above the center. When $R$ is smaller than $r$ and is chosen appropriately, the estimate bounds the transverse component.

The hypothesis $n=2$ is used in the construction of the attached graphs: the base is a disc in $\C$ and every real function on its boundary is the real part of the boundary values of a holomorphic function. This is not true for balls in $\C^{n-1}$, $n\ge3$.

\subsection{Plan of the paper}
In Section~\ref{sec:prelim} we fix the notation and collect the facts about $\kappa_\Om$ and about subharmonic functions that we need. In Section~\ref{sec:graphs} we construct the attached graphs. Section~\ref{sec:gap} contains the estimates for the gap $g_R$, and Section~\ref{sec:variation} the formulas for the variation of the graphs with the parameters. The function $h$ is defined in Section~\ref{sec:depth}. In Sections~\ref{sec:tangential} and \ref{sec:transverse} we estimate the two components of $f'(0)$. The theorems are proved in Section~\ref{sec:proofs}. In Section~\ref{sec:remarks} we discuss two examples and prove Proposition~\ref{prop:C3}.

\section{Preliminaries}\label{sec:prelim}

\subsection{Notations and conventions}
We shall use the following notation throughout.
\begin{itemize}
\item $\D$ is the open unit disc in $\C$, $\mathbb{T}=\partial\D$, and $B(a,R)$ is the open disc in $\C$ with center $a$ and radius $R$. Area measure is denoted by $dA$ and arc length by $|dz|$. We write $\avg$ for the mean with respect to normalized arc length on a circle.
\item $\langle X,Y\rangle=\sum X_j\overline{Y_j}$ is the Hermitian inner product and $|\cdot|$ the Euclidean norm in $\C^n$.
\item $\mathcal{O}(\D,\Om)$ is the set of holomorphic maps from $\D$ to $\Om$.
\item For a real-valued function $F=F(z,y)$ with $z\in\C$, $y\in\R$, we write $F_z=\partial F/\partial z$ and $F_y=\partial F/\partial y$. The differential of a function is the real differential, and $\log$ is the natural logarithm.
\item If $\rho$ is a real-valued function of class $C^2$ near a point of $\C^2$, then the Levi form of $\rho$ at this point is $\Lev_\rho(X)=\sum_{j,k}\rho_{j\bar k}X_j\overline{X_k}$, $X\in\C^2$.
\item For nonnegative $A$, $B$ we write $A\lesssim B$ if $A\le CB$, and $A\asymp B$ if $A\lesssim B\lesssim A$. The letters $C$ and $c$ denote positive constants that may change from line to line. From Section~\ref{sec:graphs} on, they depend only on the domain, the point $p$ and the objects fixed once and for all in the text. They do not depend on the point $q$, the vector $X$, the radius $R$, the holomorphic disc $f$ or the parameters of the graphs.
\end{itemize}

\subsection{The Kobayashi--Royden metric}
Let $\Om\subset\C^n$ be a bounded domain. The Kobayashi--Royden metric of $\Om$ is
\[
 \kappa_\Om(q;X):=\inf\bigl\{\alpha>0:\ \text{there exists }f\in\mathcal{O}(\D,\Om)\text{ with }f(0)=q\text{ and }\alpha f'(0)=X\bigr\},
\]
where $q\in\Om$ and $X\in\C^n$. The following result is due to Royden; it allows us to work with curves instead of chains of discs.

\begin{result}[Royden {\cite[Proposition~3 and Theorem~1]{Roy}}]\label{res:Royden}
Let $\Om\subset\C^n$ be a bounded domain. Then $\kappa_\Om$ is upper semicontinuous, and for all $x,y\in\Om$ the distance $\kob_\Om(x,y)$ is the infimum of $\int_0^1\kappa_\Om(\sigma(t);\sigma'(t))\,dt$ over all piecewise $C^1$ curves $\sigma:[0,1]\to\Om$ with $\sigma(0)=x$ and $\sigma(1)=y$.
\end{result}

We refer to the integral in Result~\ref{res:Royden} as the $\kappa_\Om$-length of $\sigma$.

\begin{lemma}\label{lem:schwarz}
Let $\Om\subset\C^n$ be a bounded domain and let $\mathsf{d}:=\diam\Om$. Then the following hold:
\begin{enumerate}
\item $|f(\zeta)-f(0)|\le\mathsf{d}\,|\zeta|$ for every $f\in\mathcal{O}(\D,\Om)$ and every $\zeta\in\D$;
\item $|X|\le\mathsf{d}\,\kappa_\Om(q;X)$ for every $q\in\Om$ and every $X\in\C^n$;
\item a piecewise $C^1$ curve in $\Om$ of $\kappa_\Om$-length $\ell$ has Euclidean length at most $\mathsf{d}\,\ell$, and $|x-y|\le\mathsf{d}\,\kob_\Om(x,y)$ for all $x,y\in\Om$.
\end{enumerate}
\end{lemma}
\begin{proof}
For a unit vector $Y\in\C^n$, the function $\langle f-f(0),Y\rangle$ is bounded by $\mathsf{d}$ on $\D$ and vanishes at $0$. Now (1) follows from the Schwarz lemma. In particular $|f'(0)|\le\mathsf{d}$, which gives (2), and (3) follows from (2) and Result~\ref{res:Royden}.
\end{proof}

\subsection{An estimate for pairs of subharmonic functions}
For a continuous function $U\ge0$ on $\D$ and $0<t<1$, put $M_t(U):=\max_{|\zeta|\le t}U(\zeta)$. The next lemma is a form, in the plane, of the monotonicity formula of Alt, Caffarelli and Friedman \cite[Lemma~5.1]{ACF}. We include a proof, since we need a version in which the functions are not assumed to vanish at the origin.

\begin{lemma}\label{lem:ACF}
There exists an absolute constant $C$ such that the following holds. Let $U,V$ be nonnegative, locally Lipschitz, subharmonic functions on $\D$ with $UV\equiv0$. Suppose that $U$ is integrable and $V$ is bounded on $\D$. Then
\[
 M_t(U)\,M_t(V)\le C\,t^2\Bigl(\int_\D U\dA\Bigr)\sup_\D V,\qquad 0<t\le\tfrac18.
\]
\end{lemma}
\begin{proof}
We may assume that $M_t(U)$ and $M_t(V)$ are positive. Let $s\in[t,1)$. By the maximum principle, the maximum of $U$ over the circle $|\zeta|=s$ is at least $M_t(U)$, and the same is true for $V$. Since $UV\equiv0$, it follows that each of the two functions has a zero on this circle. Put
\[
 I_U(s):=\int_{|\zeta|<s}|\nabla U|^2\dA,\qquad I_V(s):=\int_{|\zeta|<s}|\nabla V|^2\dA .
\]
On the circle of radius $s$ the function $U$ takes the value $0$ and a value at least $M_t(U)$. Hence, by the Cauchy--Schwarz inequality, $\int_0^{2\pi}|\partial_\theta U(se^{i\theta})|^2d\theta\ge M_t(U)^2/(2\pi)$. Dividing by $s$ and integrating over $s\in[t,2t]$, we get
\begin{equation}\label{eq:ACF1}
 I_U(2t)\ge c\,M_t(U)^2,\qquad I_V(2t)\ge c\,M_t(V)^2 .
\end{equation}

We claim that for almost every $s\in[2t,1)$
\begin{equation}\label{eq:ACF2}
 I_U(s)\le\int_{|\zeta|=s}U\,\partial_nU\,|d\zeta|\le\frac{s\,\ell_U(s)}{2\pi}\,I_U'(s),
\end{equation}
where $\ell_U(s)$ is the total angle of the set $\{U>0\}$ on the circle $|\zeta|=s$. For the first inequality, let $\varphi_\eps$ be the radial function that is $1$ for $|\zeta|\le s-\eps$, $0$ for $|\zeta|\ge s$, and linear in $|\zeta|$ in between. Since $U$ is subharmonic, $\int\nabla U\cdot\nabla(U\varphi_\eps)\dA\le0$. Therefore
\[
 \int\varphi_\eps|\nabla U|^2\dA\le\frac1\eps\int_{s-\eps<|\zeta|<s}U\,\partial_{|\zeta|}U\dA,
\]
and we let $\eps\to0$. For the second inequality, note that $\{U>0\}$ meets the circle in a union of open arcs, each of angle at most $\ell_U(s)$, and that $U$ vanishes at their endpoints. By the Poincar\'e inequality on these arcs, $\int U^2|d\zeta|\le(s\ell_U(s)/\pi)^2\int|\partial_\tau U|^2|d\zeta|$, where $\partial_\tau$ is the derivative along the circle. Together with the Cauchy--Schwarz inequality this gives
\begin{align*}
 \int_{|\zeta|=s}U\,\partial_nU\,|d\zeta|&\le\frac{s\,\ell_U(s)}{\pi}\Bigl(\int_{|\zeta|=s}|\partial_\tau U|^2|d\zeta|\Bigr)^{1/2}\Bigl(\int_{|\zeta|=s}|\partial_nU|^2|d\zeta|\Bigr)^{1/2}\\
 &\le\frac{s\,\ell_U(s)}{2\pi}\int_{|\zeta|=s}|\nabla U|^2|d\zeta| ,
\end{align*}
and the last integral is $I_U'(s)$ for almost every $s$. This proves \eqref{eq:ACF2}.

The estimate \eqref{eq:ACF2} also holds for $V$, and $\ell_U(s)+\ell_V(s)\le2\pi$. Hence, for almost every $s\in[2t,1)$,
\[
 \frac{d}{ds}\log\bigl(I_U(s)I_V(s)\bigr)\ge\frac{2\pi}{s}\Bigl(\frac1{\ell_U(s)}+\frac1{\ell_V(s)}\Bigr)\ge\frac{2\pi}{s}\cdot\frac{4}{\ell_U(s)+\ell_V(s)}\ge\frac4s .
\]
Integrating from $2t$ to $1/2$ and using \eqref{eq:ACF1}, we get
\[
 M_t(U)^2M_t(V)^2\le C\,I_U(2t)I_V(2t)\le C\,t^4\,I_U(\tfrac12)I_V(\tfrac12).
\]
It remains to bound the last two factors. Using $U\varphi^2$ as a test function, where $\varphi$ is a radial cutoff function with $\varphi=1$ on $|\zeta|\le1/2$ and $\varphi=0$ for $|\zeta|\ge5/8$, we get $I_U(\frac12)\le4\int U^2|\nabla\varphi|^2\dA\le C\,M_{5/8}(U)^2$, and $M_{5/8}(U)\le C\int_\D U\dA$ by the mean value inequality. In the same way $I_V(\frac12)\le C(\sup_\D V)^2$. This completes the proof.
\end{proof}

\section{Graphs attached to the boundary}\label{sec:graphs}

In this section we construct the holomorphic graphs described in Subsection~\ref{ss:outline} and the function that compares a point of $\Om$ with such a graph. From now on until the end of Section~\ref{sec:transverse}, $\Om\subset\C^2$ is a bounded domain and $p\in\partial\Om$ is a point such that $\partial\Om$ is $C^\infty$-smooth and pseudoconvex near $p$.

\subsection{Local coordinates}\label{ss:coord}
Translations and unitary maps of $\C^2$ do not change the statements that we want to prove. Hence we may assume that $p=0$, that the real tangent space of $\partial\Om$ at $0$ is $\{\re w=0\}$, and that there are $\varrho_0\in(0,1/8)$ and a real-valued function $F=F(z,y)$, $C^\infty$-smooth in a neighborhood of $\{|z|\le4\varrho_0\}\times[-4\varrho_0,4\varrho_0]$, such that
\[
 F(0,0)=0,\qquad dF(0,0)=0,
\]
and, with $\mathcal{N}_0:=\{(z,w)\in\C^2:|z|<4\varrho_0,\ |w|<4\varrho_0\}$ and $\rho(z,w):=\re w-F(z,\im w)$,
\[
 \Om\cap \mathcal{N}_0=\{(z,w)\in \mathcal{N}_0:\rho(z,w)<0\}.
\]
We choose $\varrho_0$ so small that $|dF|\le1/2$, that $|F(z,y)+iy|<4\varrho_0$ for $|z|,|y|\le3\varrho_0$, and that $\partial\Om$ is pseudoconvex at each point of $\partial\Om\cap \mathcal{N}_0$. We denote the points of $\Om$ close to $0$ by
\[
 q=(a,u+iv),\qquad a\in\C,\ u,v\in\R,\qquad\text{and put}\qquad d(q):=F(a,v)-u .
\]
Thus $d(q)>0$ is the vertical distance from $q$ to $\partial\Om$. Since $(a,F(a,v)+iv)\in\partial\Om$ and $|d\rho|\le2$ on $\mathcal{N}_0$, we have
\begin{equation}\label{eq:depthdist}
 \dOm(q)\le d(q)\le2\,\dOm(q),\qquad q\in\Om,\ |q|<\varrho_0 .
\end{equation}
For the second inequality, note that a point of $\partial\Om$ nearest to $q$ belongs to $\mathcal{N}_0$, since its distance from $q$ is at most $|q|$.

\subsection{Solution of the Bishop equation}
Let $\HT$ denote the harmonic conjugation operator on $\mathbb{T}$, i.e., the Fourier multiplier $-i\operatorname{sgn}(n)$, $n\in\Z$. If $\psi$ is a real-valued function on $\mathbb{T}$, then $\psi+i\HT\psi$ consists of the boundary values of a holomorphic function on $\D$ whose imaginary part vanishes at $0$.

In what follows, a prime denotes the derivative with respect to $z$, and $\partial_v$ is taken with $z$, $a$ and $R$ fixed.

\begin{lemma}\label{lem:bishop}
There exist $\varrho_1\in(0,\varrho_0/2)$, $R_1\in(0,\varrho_0/2)$ and a constant $C$ such that for all $(a,v)\in\C\times\R$ with $|a|,|v|\le2\varrho_1$ and all $R\in(0,R_1]$ there is a continuous function $P_R=P_{a,v,R}$ on $\cB(a,R)$, holomorphic in $B(a,R)$, such that
\begin{equation}\label{eq:attach}
 \re P_R(z)=F(z,\im P_R(z))\quad\text{for }z\in\partial B(a,R),\qquad \im P_R(a)=v .
\end{equation}
Moreover, the following hold:
\begin{enumerate}
\item\label{it:b1} the map $(a,v,R)\mapsto\widehat P_{a,v,R}$, where $\widehat P_{a,v,R}(\zeta):=P_{a,v,R}(a+R\zeta)$, is a $C^\infty$ map into $C^4(\cD)$, and it extends to a $C^\infty$ map in a neighborhood of $R=0$ with $\widehat P_{a,v,0}\equiv F(a,v)+iv$;
\item\label{it:b2} $|P_R'|+|\partial_vP_R|+|\partial_v^2P_R|+|(\partial_vP_R)'|\le C$ on $\cB(a,R)$;
\item\label{it:b3} given $\eps>0$, we can choose $\varrho_1$ and $R_1$ such that $|P_R|+|P_R'|+|A_R-1|\le\eps$ on $\cB(a,R)$ for all these $(a,v,R)$, where $A_R:=-i\,\partial_vP_R$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\mathcal{X}$ be the Sobolev space of real-valued functions on $\mathbb{T}$ with five derivatives in $L^2$. It is a Banach algebra that embeds in $C^4(\mathbb{T})$, and $\HT$ is bounded on $\mathcal{X}$. Since $F$ is $C^\infty$-smooth, the map
\[
 \Phi(a,v,R,\psi):=\psi-F\bigl(a+Re^{i\theta},\,v+\HT\psi\bigr)
\]
is a $C^\infty$ map from a neighborhood of the origin in $\C\times\R\times\R\times\mathcal{X}$ to $\mathcal{X}$. We have $\Phi(0,0,0,0)=0$, and the derivative of $\Phi$ with respect to $\psi$ at the origin is the identity, since $dF(0,0)=0$. By the implicit function theorem there is a $C^\infty$ family $\psi_{a,v,R}\in\mathcal{X}$, defined for small $(a,v,R)$, that solves
\[
 \psi_{a,v,R}(\theta)=F\bigl(a+Re^{i\theta},\,v+\HT\psi_{a,v,R}(\theta)\bigr).
\]
Let $\widehat P_{a,v,R}$ be the holomorphic extension of $\psi_{a,v,R}+i(v+\HT\psi_{a,v,R})$ to $\D$ and put $P_{a,v,R}(z):=\widehat P_{a,v,R}((z-a)/R)$. Then \eqref{eq:attach} holds. The map that takes $\psi\in\mathcal{X}$ to the holomorphic extension of $\psi+i\HT\psi$ is bounded from $\mathcal{X}$ to $C^4(\cD)$, by the Cauchy--Schwarz inequality for the Fourier coefficients. For $R=0$ the constant function $F(a,v)$ is a solution, and it is the one given by the implicit function theorem. This proves \ref{it:b1}.

By \ref{it:b1}, $\widehat P_{a,v,R}-\widehat P_{a,v,0}=R\int_0^1(\partial_R\widehat P)_{a,v,sR}\,ds$, and $\widehat P_{a,v,0}$ is constant in $\zeta$. Therefore the $C^3(\cD)$-norms of $\widehat P_{a,v,R}'$ and $(\partial_v\widehat P_{a,v,R})'$ are at most $CR$. Since $P_R'(z)=R^{-1}\widehat P_{a,v,R}'((z-a)/R)$, and similarly for $(\partial_vP_R)'$, we get \ref{it:b2}. To prove \ref{it:b3}, we differentiate the equation for $\psi_{a,v,R}$ with respect to $R$ and $v$ at the origin. Since $dF(0,0)=0$, this gives $\partial_R\psi=0$ and $\partial_v\psi=0$ at $(a,v,R)=(0,0,0)$. Hence, at the origin, $\partial_R\widehat P=0$ and $\partial_v\widehat P=i$. Now \ref{it:b3} follows from the formulas above by continuity.
\end{proof}

We call $(a,v,R)$ \emph{admissible} if $|a|,|v|\le\varrho_1$ and $0<R\le R_1$, where $\varrho_1$ and $R_1$ are as in Lemma~\ref{lem:bishop}. By Lemma~\ref{lem:bishop}\ref{it:b3} we may and shall assume that
\begin{equation}\label{eq:smallP}
 |P_R|\le\tfrac{\varrho_0}{4},\qquad|P_R'|\le\tfrac1{10},\qquad|A_R-1|\le\tfrac1{10}\qquad\text{on }\cB(a,R)
\end{equation}
whenever $|a|,|v|\le2\varrho_1$ and $0<R\le R_1$. We shall decrease $\varrho_1$ and $R_1$ finitely many times; this does not affect the constants obtained before. When $(a,v)$ is clear from the context, we write $B_R$ for $B(a,R)$.

\subsection{The gap and the Levi form}
For $|a|,|v|\le2\varrho_1$ and $0<R\le R_1$ we define the \emph{gap}
\[
 g_R(z)=g_{a,v,R}(z):=F(z,\im P_R(z))-\re P_R(z),\qquad z\in\cB_R .
\]
For $|z|,|y|\le3\varrho_0$ we put
\[
 \lambda(z,y):=4\Lev_\rho\Bigl(1,\frac{2F_z(z,y)}{1+iF_y(z,y)}\Bigr)\ \text{ at the point }(z,F(z,y)+iy),\qquad \lambda_R(z):=\lambda(z,\im P_R(z)).
\]

\begin{lemma}\label{lem:gap}
There exists a constant $C$ such that the following hold for $|a|,|v|\le2\varrho_1$ and $0<R\le R_1$:
\begin{enumerate}
\item\label{it:g1} $0\le\lambda_R\le C$, and there is a continuous vector field $\mathbf{b}_R$ on $B_R$ with $|\mathbf{b}_R|\le C$ such that
\begin{equation}\label{eq:pde}
 -\Delta g_R=\lambda_R+\mathbf{b}_R\cdot\nabla g_R\quad\text{on }B_R ;
\end{equation}
\item\label{it:g2} $g_R\ge0$ on $B_R$, $g_R=0$ on $\partial B_R$, and $|\nabla g_R|+|\Delta g_R|\le C$ on $B_R$.
\end{enumerate}
If, in addition, $(a,v,R)$ is admissible, then
\begin{enumerate}[resume]
\item\label{it:g3} $|\partial_vg_R|^2\le C\,g_R$ on $\cB_R$.
\end{enumerate}
\end{lemma}
\begin{proof}
We have $\rho_z=-F_z$ and $\rho_w=(1+iF_y)/2$. Hence the vector $(1,2F_z/(1+iF_y))$ is a complex tangent vector of $\partial\Om$ at $(z,F(z,y)+iy)$, and $\lambda\ge0$ by pseudoconvexity. Clearly $\lambda$ is bounded.

Since $P_R$ is holomorphic and $g_R(z)=-\rho(z,P_R(z))$, we have $-\Delta g_R=4\Lev_\rho(1,P_R')$, where the Levi form is taken at $(z,P_R(z))$. The derivatives of $\rho$ do not depend on $\re w$, and so we may replace this point by $(z,F(z,\im P_R(z))+i\im P_R(z))$. Put $T_R:=2F_z/(1+iF_y)$, where $F_z$ and $F_y$ are evaluated at $(z,\im P_R(z))$. By the chain rule,
\[
 -2(g_R)_z=-2F_z+(1+iF_y)P_R',\qquad\text{i.e.,}\qquad P_R'-T_R=-\frac{2(g_R)_z}{1+iF_y}.
\]
Therefore,
\begin{align*}
 -\Delta g_R-\lambda_R&=4\Lev_\rho(1,P_R')-4\Lev_\rho(1,T_R)\\
 &=8\re\bigl(\rho_{z\bar w}\overline{(P_R'-T_R)}\bigr)+4\rho_{w\bar w}\re\bigl((P_R'-T_R)\overline{(P_R'+T_R)}\bigr),
\end{align*}
which is a real-linear expression in $\nabla g_R$ whose coefficients are continuous and bounded by Lemma~\ref{lem:bishop}\ref{it:b2}. This proves \ref{it:g1}.

By \eqref{eq:attach}, $g_R=0$ on $\partial B_R$. Since $\Delta g_R+\mathbf{b}_R\cdot\nabla g_R=-\lambda_R\le0$, the minimum principle gives $g_R\ge0$. The bound for $\nabla g_R$ follows from Lemma~\ref{lem:bishop}\ref{it:b2}, and the bound for $\Delta g_R$ follows from \ref{it:g1}.

To prove \ref{it:g3}, let $(a,v,R)$ be admissible, fix $z\in\cB_R$ and put $\phi(v'):=g_{a,v',R}(z)$ for $|v'|\le2\varrho_1$. By \ref{it:g2} $\phi\ge0$, and by Lemma~\ref{lem:bishop}\ref{it:b2} there is a constant $C_1\ge1$ with $|\phi'|,|\phi''|\le C_1$. Let $\eps\in(0,1/C_1]$ be such that $\eps C_1\le\varrho_1$. Then $|v-\eps\phi'(v)|\le2\varrho_1$, and by Taylor's formula
\[
 0\le\phi\bigl(v-\eps\phi'(v)\bigr)\le\phi(v)-\eps\phi'(v)^2+\tfrac12C_1\eps^2\phi'(v)^2\le\phi(v)-\tfrac\eps2\phi'(v)^2 .
\]
This proves \ref{it:g3}.
\end{proof}

\subsection{The comparison function}
For $K\ge1$, $z\in\cB_R$ and $w\in\C$ we put
\begin{equation}\label{eq:H}
 \xi_R(z,w):=\frac{w-P_R(z)}{A_R(z)},\qquad H_R(z,w):=\xi_R(z,w)+K\,\xi_R(z,w)^2 .
\end{equation}

\begin{lemma}\label{lem:barrier}
There exists $K\ge1$ such that, after decreasing $\varrho_1$ and $R_1$ if necessary, there is a neighborhood $\mathcal{N}_1\subset\{|z|<\varrho_0,\ |w|<\varrho_0/2\}$ of $0$ in $\C^2$ for which the following hold. Let $(a,v,R)$ be admissible and let $(z,w)\in \mathcal{N}_1$ with $z\in\cB_R$. Then $|\xi_R(z,w)|\le1/(4K)$. If, in addition, $(z,w)\in\Om$, then
\begin{equation}\label{eq:barrier}
 \re H_R(z,w)\le K\,g_R(z).
\end{equation}
\end{lemma}
\begin{proof}
Let $(z,w)\in\Om\cap \mathcal{N}_0$ with $z\in\cB_R$, and write $\xi=\xi_R(z,w)$, $y=\im P_R(z)$. We have $w=P_R(z)+A_R(z)\xi$ and $\re w<F(z,\im w)$. By Taylor's formula at $y$,
\[
 \re P_R(z)+\re(A_R\xi)\le F(z,y)+F_y(z,y)\im(A_R\xi)+C|\xi|^2 .
\]
Here and below $A_R$ and $g_R$ are evaluated at $z$, and $F_y$ at $(z,y)$. Since $\re(A_R\xi)-F_y\im(A_R\xi)=\re((1+iF_y)A_R\,\xi)$, this says that
\[
 \re\bigl((1+iF_y)A_R\bigr)\re\xi\le g_R+\im\bigl((1+iF_y)A_R\bigr)\im\xi+C|\xi|^2 .
\]
By \eqref{eq:smallP} and $|F_y|\le1/2$, we have $\re((1+iF_y)A_R)\ge1/2$. By the definition of $A_R$,
\[
 \im\bigl((1+iF_y)A_R\bigr)=F_y\,\partial_v\im P_R-\partial_v\re P_R=\partial_vg_R .
\]
By Lemma~\ref{lem:gap}\ref{it:g3}, $|\partial_vg_R\,\im\xi|\le C(g_R+(\im\xi)^2)$. Hence there is a constant $C_0\ge1$ such that, with $x=\re\xi$,
\begin{equation}\label{eq:xbound}
 x\le C_0\bigl(g_R+x^2+(\im\xi)^2\bigr).
\end{equation}
The constant $C_0$ remains valid if $\varrho_1$ and $R_1$ are decreased. Put $K:=4C_0$. By Lemma~\ref{lem:bishop}\ref{it:b3} we can decrease $\varrho_1$ and $R_1$ and choose $\mathcal{N}_1$ such that $|\xi_R(z,w)|\le1/(4K)$ for all admissible $(a,v,R)$ and all $(z,w)\in \mathcal{N}_1$ with $z\in\cB_R$.

Now let $(z,w)\in\Om\cap \mathcal{N}_1$ with $z\in\cB_R$. If $x<0$, then $\re H_R(z,w)\le x+Kx^2=x(1+Kx)\le0$. Suppose that $x\ge0$. By \eqref{eq:xbound}, $-(\im\xi)^2\le-x/C_0+g_R+x^2$. Therefore
\[
 \re H_R(z,w)=x+Kx^2-K(\im\xi)^2\le x\bigl(1-K/C_0+2Kx\bigr)+Kg_R\le Kg_R,
\]
since $K/C_0=4$ and $2Kx\le1$. This completes the proof.
\end{proof}

From now on we fix $K$, $\varrho_1$, $R_1$ and $\mathcal{N}_1$ as in Lemma~\ref{lem:barrier}. Since $\varrho_0<1/8$, we have
\begin{equation}\label{eq:U1}
 |z-z'|<1\quad\text{and}\quad|w|<\tfrac1{16}\qquad\text{for all }(z,w),(z',w')\in \mathcal{N}_1 .
\end{equation}

\section{Estimates for the gap}\label{sec:gap}

In this section we bound the gap $g_R$ in terms of the function $\lambda_R$. For admissible $(a,v,R)$ put
\begin{gather*}
 \nu_R:=-\Delta g_R,\qquad m_R:=\int_{B_R}\lambda_R\dA,\qquad\omega_R(z):=1-\frac{|z-a|}R,\\
 \gamma_R:=\re P_R(a),\qquad D_R:=g_R(a)=F(a,v)-\gamma_R .
\end{gather*}
The function $\nu_R$ may change sign, whereas $\lambda_R\ge0$. The number $D_R$ is the vertical distance from the center of the graph to $\partial\Om$. We write $\partial_n$ for the outward normal derivative on $\partial B_R$. By Lemma~\ref{lem:gap}\ref{it:g2}, $\partial_ng_R\le0$.

\begin{lemma}\label{lem:flux}
There exist $R_2\in(0,R_1]$ and a constant $C\ge1$ such that the following hold for all admissible $(a,v,R)$ with $R\le R_2$:
\begin{enumerate}
\item\label{it:f1} $\displaystyle\int_{B_R}|\nu_R|\dA\le C\,m_R$;
\item\label{it:f2} $\displaystyle C^{-1}m_R\le\int_{\partial B_R}(-\partial_ng_R)\dl\le C\,m_R$;
\item\label{it:f3} $\displaystyle\int_{B_R}\omega_R|\nu_R|\dA\le C\int_{B_R}\omega_R\lambda_R\dA$.
\end{enumerate}
\end{lemma}
\begin{proof}
We may assume that $a=0$. Let $G_R$ be the Green function of $-\Delta$ on $B_R$, i.e.,
\[
 G_R(x,y)=\frac1{2\pi}\log\frac{|R^2-\bar yx|}{R|x-y|}.
\]
A direct computation gives
\[
 |\nabla_xG_R(x,y)|=\frac{R^2-|y|^2}{2\pi\,|x-y|\,|R^2-\bar yx|}.
\]
Now $R^2-|y|^2\le2R^2\omega_R(y)$, and $|R^2-\bar yx|$ is at least $R^2\omega_R(y)$ and at least $R|x-y|$. The last inequality follows from
\begin{equation}\label{eq:mobius}
 |R^2-\bar yx|^2=R^2|x-y|^2+(R^2-|x|^2)(R^2-|y|^2).
\end{equation}
Hence
\[
 |\nabla_xG_R(x,y)|\le C\min\Bigl\{\frac1{|x-y|},\frac{R\,\omega_R(y)}{|x-y|^2}\Bigr\}.
\]
Since $\omega_R(x)\le\omega_R(y)+|x-y|/R$, it follows that
\[
 \int_{B_R}|\nabla_xG_R(x,y)|\dA(x)\le CR,\qquad
 \int_{B_R}\omega_R(x)|\nabla_xG_R(x,y)|\dA(x)\le CR\,\omega_R(y).
\]
By Lemma~\ref{lem:gap}\ref{it:g2}, $g_R(x)=\int_{B_R}G_R(x,y)\nu_R(y)\dA(y)$. Let $\omega$ be one of the functions $1$ and $\omega_R$. Then, by the last two estimates and \eqref{eq:pde},
\[
 \int_{B_R}\omega|\nabla g_R|\dA\le CR\int_{B_R}\omega|\nu_R|\dA,\qquad
 \int_{B_R}\omega|\nu_R|\dA\le\int_{B_R}\omega\lambda_R\dA+CR\int_{B_R}\omega|\nu_R|\dA .
\]
The integrals are finite, since $\nu_R$ is bounded. For $R\le R_2$ with $R_2$ sufficiently small, the last term can be absorbed, and we obtain \ref{it:f1} and \ref{it:f3}. Finally, by the divergence theorem,
\[
 \int_{\partial B_R}(-\partial_ng_R)\dl=\int_{B_R}\nu_R\dA=m_R+\int_{B_R}\mathbf{b}_R\cdot\nabla g_R\dA,
\]
and the last integral is at most $CR\,m_R$ in absolute value. Decreasing $R_2$, we get \ref{it:f2}.
\end{proof}

\begin{lemma}\label{lem:pointwise}
There exists a constant $C$ such that for all admissible $(a,v,R)$ with $R\le R_2$, all $\eta\in(0,1/2)$ and all $x\in B_R$
\[
 g_R(x)\le C\log\frac e\eta\,\min\Bigl\{m_R,\ \frac1{\omega_R(x)}\int_{B_R}\omega_R\lambda_R\dA\Bigr\}+C\,\eta^2\log\frac e\eta .
\]
\end{lemma}
\begin{proof}
Let $a=0$ and let $x,y\in B_R$. Since $|R^2-\bar yx|\le2R^2$ and $R\le1/2$, we have $G_R(x,y)\le\frac1{2\pi}\log\frac{2R}{|x-y|}\le\frac1{2\pi}\log\frac1{|x-y|}$. We claim that
\begin{equation}\label{eq:greenfar}
 G_R(x,y)\le C\,\frac{\omega_R(y)}{\omega_R(x)}\qquad\text{if }\omega_R(y)<\tfrac12\omega_R(x).
\end{equation}
In this case $|x-y|\ge R(\omega_R(x)-\omega_R(y))\ge\frac12R\,\omega_R(x)$. By \eqref{eq:mobius},
\[
 G_R(x,y)=\frac1{4\pi}\log\Bigl(1+\frac{(R^2-|x|^2)(R^2-|y|^2)}{R^2|x-y|^2}\Bigr)\le\frac1{4\pi}\cdot\frac{4R^4\,\omega_R(x)\,\omega_R(y)}{R^2|x-y|^2}\le\frac{4}{\pi}\cdot\frac{\omega_R(y)}{\omega_R(x)},
\]
which proves the claim.

Now $g_R(x)\le\int_{B_R}G_R(x,y)|\nu_R(y)|\dA(y)$, and we split the integral at $|x-y|=\eta$. Since $|\nu_R|\le C$, the part over $|x-y|<\eta$ is at most $C\int_0^\eta s\log(1/s)\,ds\le C\eta^2\log(e/\eta)$. If $|x-y|\ge\eta$, then $G_R(x,y)\le\log(e/\eta)$. Hence, by Lemma~\ref{lem:flux}\ref{it:f1}, the part over $|x-y|\ge\eta$ is at most $C\log(e/\eta)\,m_R$. On the other hand, $G_R(x,y)\le C\log(e/\eta)\,\omega_R(y)/\omega_R(x)$ for all $y$ with $|x-y|\ge\eta$: this follows from \eqref{eq:greenfar} if $\omega_R(y)<\frac12\omega_R(x)$, and from $G_R(x,y)\le\log(e/\eta)$ otherwise. By Lemma~\ref{lem:flux}\ref{it:f3}, the part over $|x-y|\ge\eta$ is therefore also at most $C\log(e/\eta)\,\omega_R(x)^{-1}\int_{B_R}\omega_R\lambda_R\dA$. This completes the proof.
\end{proof}

\section{Variation of the graphs}\label{sec:variation}

In this section we compute how the graphs, the height of their centers and the mass $m_R$ change with the parameters. Let $t\mapsto(a(t),v(t),R(t))$ be a $C^1$ curve of admissible triples with $R(t)<R_2$. We denote by a dot the derivative with respect to $t$ at a fixed value of $t$, and we write $(a,v,R)$ for the triple at this value. Put
\[
 Y(z):=\dot P_R(z),\qquad z\in B_R,
\]
where the derivative is taken at the fixed point $z$. With $\zeta=(z-a)/R$, Lemma~\ref{lem:bishop}\ref{it:b1} gives
\begin{equation}\label{eq:Ydef}
 Y(z)=\frac{\partial\widehat P}{\partial t}(\zeta)-P_R'(z)\,(\dot a+\dot R\,\zeta).
\end{equation}
Hence $Y$ is holomorphic in $B_R$ and extends continuously to $\cB_R$. We also put
\[
 S:=|\dot R|+|\dot a|,\qquad\beta:=\dot v-\im(P_R'(a)\dot a),\qquad\varsigma(z):=\dot R+\re\Bigl(\dot a\,\frac{\overline{z-a}}R\Bigr)\quad(z\in\partial B_R).
\]
Thus $\varsigma$ is the normal velocity of the circle $\partial B_R$.

\begin{lemma}\label{lem:variation}
There exists a constant $C$ such that, in the situation above, the following hold:
\begin{enumerate}
\item\label{it:v1} $\im Y(a)=\beta$, and on $\partial B_R$
\[
 \re\Bigl(\frac{Y}{A_R}\Bigr)=\frac{\varsigma\,\partial_ng_R}{\theta_R\,(1+F_y^2)},\qquad\theta_R:=\partial_v\im P_R,
\]
where $F_y$ is evaluated at $(z,\im P_R(z))$;
\item\label{it:v2} $\displaystyle|Y(a)|+R\,|Y'(a)|+R^{-2}\int_{B_R}|Y|\dA\le C\Bigl(|\beta|+\frac{m_R\,S}R\Bigr)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Differentiating the identity $\im\widehat P(0)=v$ and using \eqref{eq:Ydef} at $\zeta=0$, we get $\im Y(a)+\im(P_R'(a)\dot a)=\dot v$, i.e., $\im Y(a)=\beta$. Next, let $|\zeta|=1$, $z=a+R\zeta$ and $\dot z:=\dot a+\dot R\zeta$. Differentiating $\re\widehat P(\zeta)=F(a+R\zeta,\im\widehat P(\zeta))$ with respect to $t$ and using \eqref{eq:Ydef}, we obtain
\[
 \re Y-F_y\im Y=2\re(F_z\dot z)-\re\bigl((1+iF_y)P_R'\,\dot z\bigr)=2\re\bigl((g_R)_z\,\dot z\bigr).
\]
The right-hand side is the derivative of $g_R$ in the direction $\dot z$. Since $g_R$ vanishes on $\partial B_R$, it is equal to $\varsigma\,\partial_ng_R$. Therefore
\begin{equation}\label{eq:bdryY}
 \re Y-F_y\im Y=\varsigma\,\partial_ng_R\qquad\text{on }\partial B_R .
\end{equation}
Applying this to the curve with $\dot a=0$, $\dot R=0$, $\dot v=1$, we get $\re\partial_vP_R=F_y\im\partial_vP_R$, i.e., $\partial_vP_R=(F_y+i)\theta_R$ and $A_R=(1-iF_y)\theta_R$ on $\partial B_R$. Hence
\[
 \re\frac Y{A_R}=\frac{\re(Y(1+iF_y))}{\theta_R(1+F_y^2)}=\frac{\re Y-F_y\im Y}{\theta_R(1+F_y^2)},
\]
and \ref{it:v1} follows from \eqref{eq:bdryY}.

By \eqref{eq:smallP}, $\theta_R=\re A_R\in[9/10,11/10]$. Hence, by \ref{it:v1} and Lemma~\ref{lem:flux}\ref{it:f2}, the mean of $|\re(Y/A_R)|$ over $\partial B_R$ is at most $Cm_RS/R$. By the mean value property, the same bound holds for $|\re(Y/A_R)(a)|$. Since $A_R(a)=-i(\partial_v\gamma_R+i)=1-i\,\partial_v\gamma_R$, we have
\begin{equation}\label{eq:center}
 \re\frac{Y(a)}{A_R(a)}=\frac{\re Y(a)-(\partial_v\gamma_R)\,\beta}{1+(\partial_v\gamma_R)^2}.
\end{equation}
This gives the bound for $|Y(a)|$. For $|\zeta|<1$ the Schwarz integral formula gives
\[
 \frac Y{A_R}(a+R\zeta)=\avg_{\tau\in\mathbb{T}}\Bigl[\re\frac{Y}{A_R}(a+R\tau)\,\frac{\tau+\zeta}{\tau-\zeta}\Bigr]+i\im\frac{Y(a)}{A_R(a)} .
\]
The integral of $|(\tau+\zeta)/(\tau-\zeta)|\le2/|\tau-\zeta|$ over $\zeta\in\D$ is bounded independently of $\tau\in\mathbb{T}$, and the derivative of this kernel at $\zeta=0$ is bounded. Therefore
\[
 R^{-2}\int_{B_R}\Bigl|\frac Y{A_R}\Bigr|\dA+R\,\Bigl|\Bigl(\frac Y{A_R}\Bigr)'(a)\Bigr|\le C\Bigl(|\beta|+\frac{m_RS}R\Bigr).
\]
Since $A_R$ and $A_R'$ are bounded, \ref{it:v2} follows.
\end{proof}

\begin{lemma}\label{lem:radial}
There exists a constant $C\ge1$ such that the following hold for all admissible $(a,v,R)$ with $R<R_2$:
\begin{enumerate}
\item\label{it:r1} $\displaystyle C^{-1}\frac{m_R}R\le\partial_RD_R\le C\,\frac{m_R}R$;
\item\label{it:r2} $\displaystyle|\partial_RP_R'(a)|\le C\,\frac{m_R}{R^2}$;
\item\label{it:r3} $\displaystyle\int_{B_R}|\partial_RP_R|\dA\le C\,R\,m_R$.
\end{enumerate}
\end{lemma}
\begin{proof}
We apply Lemma~\ref{lem:variation} to the curve with $\dot a=0$, $\dot v=0$, $\dot R=1$. Then $\beta=0$, $S=1$ and $\varsigma\equiv1$. Now \ref{it:r2} and \ref{it:r3} follow from Lemma~\ref{lem:variation}\ref{it:v2}. Moreover, $\re(Y/A_R)\le0$ on $\partial B_R$, and by Lemma~\ref{lem:flux}\ref{it:f2} the mean of $-\re(Y/A_R)$ over $\partial B_R$ is comparable to $m_R/R$. By the mean value property and \eqref{eq:center}, $-\partial_R\gamma_R=-\re Y(a)$ is comparable to $m_R/R$. Since $D_R=F(a,v)-\gamma_R$, this proves \ref{it:r1}.
\end{proof}

\begin{lemma}\label{lem:mass}
There exists a constant $C\ge1$ such that the following hold.
\begin{enumerate}
\item\label{it:m1} For a curve of admissible triples as above,
\[
 \Bigl|\dot m_R-\int_{\partial B_R}\lambda_R\,\varsigma\dl\Bigr|\le C\bigl(R^2|\beta|+R\,m_R\,S\bigr).
\]
\item\label{it:m2} $m_s\le C\,m_R$ for all admissible $(a,v,R)$ with $R\le R_2$ and all $s\in(0,R]$.
\end{enumerate}
\end{lemma}
\begin{proof}
Differentiating $m_R=\int_{B_R}\lambda(z,\im P_R(z))\dA(z)$, we get
\[
 \dot m_R=\int_{\partial B_R}\lambda_R\,\varsigma\dl+\int_{B_R}\lambda_y(z,\im P_R(z))\,\im Y(z)\dA(z),
\]
where $\lambda_y=\partial\lambda/\partial y$ is bounded. Hence \ref{it:m1} follows from Lemma~\ref{lem:variation}\ref{it:v2}. In particular, $\partial_Rm_R\ge-CRm_R$ for $R<R_2$, i.e., $R\mapsto\exp(CR^2/2)\,m_R$ is nondecreasing. This proves \ref{it:m2}.
\end{proof}

\section{The radius and the depth associated with a point}\label{sec:depth}

In this section we define the function $h$ of Theorem~\ref{thm:metric} and bound its derivative. For admissible $(a,v,R)$ with $R\le R_2$ put
\[
 J_R:=\int_{\partial B_R}\lambda_R\dl .
\]
By Lemma~\ref{lem:radial}\ref{it:r1} and Lemma~\ref{lem:mass}\ref{it:m1}, applied to the curve with $\dot a=0$, $\dot v=0$, $\dot R=1$, there are $R_0\in(0,R_2)$ and $c_0\in(0,1]$ such that
\begin{equation}\label{eq:increase}
 \partial_R(D_R+m_R)\ge c_0\,\frac{m_R}R+J_R,\qquad|a|,|v|\le\varrho_1,\ 0<R\le R_0 .
\end{equation}
We fix $R_0$ and a nondecreasing function $\chi\in C^\infty([0,R_0])$ such that $\chi=0$ on $[0,R_0/2]$ and $\chi'>0$ on $(R_0/2,R_0]$. The function $\chi$ is needed only to define a radius when $m_R$ vanishes, for instance when $\partial\Om$ is Levi flat near $p$. We also fix a number $\eta_0$ with $0<\eta_0<\min\{\chi(R_0),e^{-2}\}$ and put
\[
 \mathcal{U}:=\bigl\{q=(a,u+iv)\in\Om\cap \mathcal{N}_1:|a|,|v|<\varrho_1,\ d(q)<\eta_0\bigr\}.
\]
From now on the constants may also depend on $R_0$, $\chi$ and $\eta_0$. By \eqref{eq:depthdist}, $\mathcal{U}$ contains all the points of $\Om$ in a neighborhood of $0$.

\begin{lemma}\label{lem:depth}
For every $q=(a,u+iv)\in\mathcal{U}$ there is a unique $r=r(q)\in(0,R_0)$ such that
\begin{equation}\label{eq:radius}
 d(q)=D_r+m_r+\chi(r),
\end{equation}
where $D_r$ and $m_r$ are defined with the parameters $(a,v)$. The functions $r$ and
\begin{equation}\label{eq:h}
 h(q):=m_r+\chi(r)=\gamma_r-u
\end{equation}
are of class $C^1$ on $\mathcal{U}$, and $h>0$.
\end{lemma}
\begin{proof}
Put $\Theta(R):=D_R+m_R+\chi(R)$ for $0<R\le R_0$. By Lemma~\ref{lem:bishop}\ref{it:b1}, $\Theta$ is a $C^1$ function of $(a,v,R)$ and $\Theta(R)\to0$ as $R\to0$. We have $\partial_R\Theta\ge c_0m_R/R+J_R+\chi'(R)\ge0$. We claim that $\partial_R\Theta(R)>0$ whenever $\Theta(R)>0$. This is clear if $m_R>0$. If $m_R=0$, then $\nu_R=0$ almost everywhere by Lemma~\ref{lem:flux}\ref{it:f1}, and so $g_R\equiv0$ and $D_R=0$. Hence $\chi(R)=\Theta(R)>0$, which gives $R>R_0/2$ and $\chi'(R)>0$. This proves the claim. Since $0<d(q)<\chi(R_0)\le\Theta(R_0)$, the equation $\Theta(R)=d(q)$ has exactly one solution $r\in(0,R_0)$, and $r$ is a $C^1$ function of $q$ by the implicit function theorem. Therefore $h$ is of class $C^1$. The two expressions for $h$ in \eqref{eq:h} agree because $d(q)-D_r=\gamma_r-u$. Finally, if $h(q)=0$, then $m_r=0$ and $\chi(r)=0$; as we have just seen, this gives $\Theta(r)=0$, which contradicts $d(q)>0$.
\end{proof}

For $q\in\mathcal{U}$ we put
\[
 L=L(q):=\log\frac e{h(q)} .
\]
Since $h(q)\le d(q)<e^{-2}$, we have $L>3$ and $\log L>1$. When $q$ is fixed, we write $r$, $h$ and $L$ for $r(q)$, $h(q)$ and $L(q)$.

\begin{lemma}\label{lem:size}
There exists a constant $C\ge1$ such that the following hold for every $q\in\mathcal{U}$:
\begin{enumerate}
\item\label{it:s1} $h\le d(q)\le C\,h\,L$;
\item\label{it:s2} $h\le C\,r^2$, and consequently $\log(1/r)\le C\,L$;
\item\label{it:s3} $m_R\le C\,h$ and $\sup_{B_R}g_R\le C\,h\,L$ for all $R\in(0,r]$.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $\lambda$ is bounded, $m_r\le Cr^2$, and $\chi(r)\le Cr^2$ because $\chi=0$ on $[0,R_0/2]$. This gives \ref{it:s2}. By Lemma~\ref{lem:mass}\ref{it:m2}, $m_R\le Cm_r\le Ch$ for $R\le r$. Since $h<1/2$, we can apply Lemma~\ref{lem:pointwise} with $\eta=h$. This gives $g_R\le C(Lm_R+h^2L)\le ChL$ on $B_R$ and proves \ref{it:s3}. For $R=r$ and $x=a$ we get $D_r\le ChL$, and \ref{it:s1} follows, since $d(q)=D_r+h$.
\end{proof}

The next lemma bounds the derivative of $h$.

\begin{lemma}\label{lem:derivative}
There exists a constant $C$ such that for every $q=(a,u+iv)\in\mathcal{U}$ and every $X=(X_1,X_2)\in\C^2$
\[
 |dh_q(X)|\le C\Bigl(|X_2-P_r'(a)X_1|+\frac hr\,|X_1|\Bigr),
\]
where $P_r=P_{a,v,r}$ with $r=r(q)$.
\end{lemma}
\begin{proof}
Let $q(t)$ be a $C^1$ curve in $\mathcal{U}$ with $q(0)=q$ and $\dot q=X$, i.e., $\dot a=X_1$ and $\dot u+i\dot v=X_2$. Put $\mathcal{E}:=|X_2-P_r'(a)X_1|$.

We first keep the radius $R=r$ fixed. By definition, $\beta=\im(X_2-P_r'(a)X_1)$, and so $|\beta|\le\mathcal{E}$. The derivative of $\gamma_r-u$ along the curve, with the radius fixed, is $\re(Y(a)+P_r'(a)X_1-X_2)$. By Lemma~\ref{lem:variation}\ref{it:v2} with $S=|X_1|$, it is at most
\begin{equation}\label{eq:fixedrad}
 C\Bigl(\mathcal{E}+\frac{m_r}r|X_1|\Bigr)
\end{equation}
in absolute value. By Lemma~\ref{lem:mass}\ref{it:m1}, the derivative of $m_r$ with the radius fixed is at most $J_r|X_1|+C(r^2\mathcal{E}+r\,m_r|X_1|)$ in absolute value.

Now we differentiate the identity $\gamma_r-u-m_r-\chi(r)=0$ along the curve. The derivative of the left-hand side with respect to the radius is $-\partial_R(D_R+m_R+\chi(R))$ at $R=r$. Hence, by \eqref{eq:increase} and the bounds above,
\[
 \Bigl(\frac{m_r}r+J_r+\chi'(r)\Bigr)|\dot r|\le C\Bigl(\mathcal{E}+\Bigl(\frac{m_r}r+J_r\Bigr)|X_1|\Bigr).
\]
By Lemma~\ref{lem:radial}\ref{it:r1}, the contribution of $\dot r$ to the derivative of $h=\gamma_r-u$ is at most $C(m_r/r)|\dot r|$. If $m_r=0$, this contribution is zero. If $m_r>0$, it is at most
\[
 C\,\frac{m_r/r}{m_r/r+J_r+\chi'(r)}\Bigl(\mathcal{E}+\Bigl(\frac{m_r}r+J_r\Bigr)|X_1|\Bigr)\le C\Bigl(\mathcal{E}+\frac{m_r}r|X_1|\Bigr).
\]
Together with \eqref{eq:fixedrad} and $m_r\le h$, this proves the lemma.
\end{proof}

In Section~\ref{sec:transverse} we shall also use radii that are much smaller than $r$.

\begin{lemma}\label{lem:small}
There exists a constant $C$ such that for every $q=(a,u+iv)\in\mathcal{U}$ and every $R\in(0,r]$
\[
 |\gamma_R-u|\le C\,h\Bigl(1+\log\frac rR\Bigr)\qquad\text{and}\qquad|P_R'(a)-P_r'(a)|\le C\,\frac hR .
\]
\end{lemma}
\begin{proof}
We have $m_s\le Ch$ for $s\le r$ by Lemma~\ref{lem:size}\ref{it:s3}. By Lemma~\ref{lem:radial}\ref{it:r1} and \ref{it:r2}, $|\gamma_R-\gamma_r|\le Ch\int_R^rs^{-1}ds$ and $|P_R'(a)-P_r'(a)|\le Ch\int_R^rs^{-2}ds$. Since $\gamma_r-u=h$, the lemma follows.
\end{proof}

\section{The tangential component}\label{sec:tangential}

For $q\in\mathcal{U}$ let $\Fq$ denote the set of all holomorphic maps $f=(Z,W):\D\to\Om\cap \mathcal{N}_1$ with $f(0)=q$. In this section we prove the following estimate for the first component.

\begin{proposition}\label{prop:tangential}
There exists a constant $c_*\in(0,1/8]$ such that for every $q=(a,u+iv)\in\mathcal{U}$ and every $f=(Z,W)\in\Fq$
\[
 |Z(\zeta)-a|\le\frac{r}2\quad\text{for }|\zeta|\le t_*,\qquad\text{where }t_*:=\frac{c_*}{L\,(\log L)^{1/2}} .
\]
In particular, $|Z'(0)|\le r/(2t_*)$.
\end{proposition}

We fix $q=(a,u+iv)\in\mathcal{U}$ and $f=(Z,W)\in\Fq$ for the rest of this section, and put
\[
 \mu(t):=\max_{|\zeta|\le t}|Z(\zeta)-a|,\qquad0\le t<1 .
\]
By \eqref{eq:U1}, $|Z-a|<1$ on $\D$. Hence the Schwarz lemma gives
\begin{equation}\label{eq:mu}
 \mu(t)\le t,\qquad0\le t<1 .
\end{equation}

\subsection{Two subharmonic functions}
For $0<R\le R_0$ we define functions on $\D$ by
\[
 U_R:=\begin{cases}\max\{\re H_R(Z,W),0\}&\text{where }|Z-a|<R,\\0&\text{elsewhere,}\end{cases}\qquad
 V_R:=\log^+\frac{|Z-a|}R ,
\]
where $H_R$ is as in \eqref{eq:H} and $\log^+x:=\max\{\log x,0\}$, $\log^+0:=0$.

\begin{lemma}\label{lem:UV}
Let $0<R\le R_0$. Then $U_R$ and $V_R$ are nonnegative, locally Lipschitz, subharmonic functions on $\D$ with $U_RV_R\equiv0$. Moreover, $\sup_\D V_R\le\log(1/R)$, and
\[
 U_R\le K\,g_R(Z)\quad\text{on the set where }|Z-a|<R .
\]
\end{lemma}
\begin{proof}
The assertions about $V_R$ are clear, since $|Z-a|<1$. The bound for $U_R$ is \eqref{eq:barrier}. Put $G:=\{\zeta\in\D:|Z(\zeta)-a|<R\}$. The function $H_R(Z,W)$ is holomorphic on $G$, and so $U_R$ is subharmonic there. Since $g_R$ is continuous on $\cB_R$ and vanishes on $\partial B_R$, the bound for $U_R$ shows that $U_R(\zeta)\to0$ as $\zeta\in G$ tends to a point of $\D\setminus G$. Hence $U_R$ is continuous on $\D$. It is nonnegative and satisfies the mean value inequality trivially at the points where it vanishes. Therefore $U_R$ is subharmonic on $\D$.

The functions $P_R$, $A_R$ and their first derivatives are bounded on $B_R$ for the given $R$. Hence the gradient of $\re H_R(Z,W)$ is bounded on $G\cap\{|\zeta|\le s\}$ for each $s<1$. Let $\zeta_1,\zeta_2\in\{|\zeta|\le s\}$. If the segment joining them is contained in $G$, then $|U_R(\zeta_1)-U_R(\zeta_2)|\le C_{R,s}|\zeta_1-\zeta_2|$. Otherwise $U_R$ vanishes at a point of the segment, and we get the same estimate by considering the first and the last such points. Thus $U_R$ is locally Lipschitz.
\end{proof}

\subsection{Larger radii}
Let $\Lambda\ge2$ be a constant such that
\begin{equation}\label{eq:Lambda}
 D_R-D_r\ge3\,m_r\qquad\text{whenever }\Lambda r\le R\le R_0 .
\end{equation}
Such a constant exists: by Lemma~\ref{lem:radial}\ref{it:r1} and Lemma~\ref{lem:mass}\ref{it:m2}, $D_R-D_r\ge c\int_r^Rm_s\,s^{-1}ds\ge c\,m_r\log(R/r)$. For $R>0$ put
\[
 E_R:=u-\gamma_R=D_R-d(q).
\]
Thus $E_R$ is the height of $q$ above the center of the graph of $P_R$.

\begin{lemma}\label{lem:larger}
There exists a constant $C$ such that the following hold if $4\Lambda r\le R_0$ and $\Lambda r\le R\le4\Lambda r$:
\begin{enumerate}
\item\label{it:l1} $h=m_r$, $\ 2h\le E_R<1$ and $D_R-D_r\le2E_R$;
\item\label{it:l2} $U_R(0)\ge\frac14E_R$;
\item\label{it:l3} $\displaystyle\int_{B_R}\omega_R\lambda_R\dA\le C\,E_R$.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{it:l1} Since $r\le R_0/8$, we have $\chi(r)=0$ and $h=m_r$. By \eqref{eq:radius}, $E_R=D_R-D_r-h$, and by \eqref{eq:Lambda} this is at least $2h$. Hence $D_R-D_r=E_R+h\le2E_R$. By \eqref{eq:smallP} and \eqref{eq:U1}, $E_R\le|u|+|\gamma_R|<1$.

\ref{it:l2} Since $\im P_R(a)=v$, we have $\xi_R(q)=(u-\gamma_R)/A_R(a)=E_R/A_R(a)$. By \eqref{eq:smallP}, $\re\xi_R(q)\ge\frac45|\xi_R(q)|$ and $|\xi_R(q)|\ge\frac{10}{11}E_R$. Since $|\xi_R(q)|\le1/(4K)$ by Lemma~\ref{lem:barrier}, we obtain
\[
 \re H_R(q)\ge\re\xi_R(q)-K|\xi_R(q)|^2\ge\bigl(\tfrac45-\tfrac14\bigr)|\xi_R(q)|\ge\tfrac14E_R .
\]

\ref{it:l3} Let $0<s<R$. We compare the integral of $\lambda_R$ over $B_s$ with $m_s$ by increasing the radius of the graph from $s$ to $R$ and keeping the domain of integration fixed. Since $\lambda_y$ is bounded, Lemma~\ref{lem:radial}\ref{it:r3} gives
\[
 \int_{B_s}\lambda_R\dA\le m_s+C\int_s^R\int_{B_\tau}|\partial_\tau P_\tau|\dA\,d\tau\le m_s+C\int_s^R\tau\,m_\tau\,d\tau .
\]
By Fubini's theorem, $\int_0^R\bigl(\int_{B_s}\lambda_R\dA\bigr)ds=R\int_{B_R}\omega_R\lambda_R\dA$. Integrating the last estimate over $s\in(0,R)$ and dividing by $R$, we get
\[
 \int_{B_R}\omega_R\lambda_R\dA\le\frac1R\int_0^Rm_s\,ds+\frac CR\int_0^R\tau^2m_\tau\,d\tau\le\frac CR\int_0^Rm_s\,ds .
\]
We split the last integral at $s=r$. By Lemma~\ref{lem:mass}\ref{it:m2}, the part over $(0,r)$ contributes at most $Cm_r=Ch$. By Lemma~\ref{lem:radial}\ref{it:r1}, the part over $(r,R)$ contributes at most $C\int_r^Rm_s\,s^{-1}ds\le C(D_R-D_r)$. Now \ref{it:l3} follows from \ref{it:l1}.
\end{proof}

The estimate in Lemma~\ref{lem:larger}\ref{it:l3} involves the weight $\omega_R$, which is small near $\partial B_R$. The full mass $m_R$ need not be bounded by a multiple of $E_R$ for an individual $R$, since most of the mass may be concentrated in a thin annulus near $\partial B_R$. We deal with this by averaging over $R$.

\begin{lemma}\label{lem:average}
There exists a constant $C$ such that if $4\Lambda r\le R_0$, then there is $R\in[\Lambda r,4\Lambda r]$ with
\[
 \int_\D U_R\dA\le C\,E_R\,L\log L .
\]
\end{lemma}
\begin{proof}
Put $\mathcal{I}:=[\Lambda r,4\Lambda r]$, and let $|\mathcal{S}|:=\int_{\mathcal{S}}R^{-1}dR$ denote the logarithmic measure of a measurable set $\mathcal{S}\subset\mathcal{I}$. Thus $|\mathcal{I}|=\log4$. By Lemma~\ref{lem:radial}\ref{it:r1}, $m_R/R\le C\partial_RD_R=C\partial_RE_R$. Hence, by Lemma~\ref{lem:larger}\ref{it:l1},
\[
 \int_{\mathcal{I}}\frac{m_R}{E_R}\,\frac{dR}R\le C\int_{\mathcal{I}}\frac{\partial_RE_R}{E_R}\,dR=C\log\frac{E_{4\Lambda r}}{E_{\Lambda r}}\le C\log\frac1{2h}\le C\,L .
\]
By Chebyshev's inequality there is a constant $C_1$ such that the set $\mathcal{S}:=\{R\in\mathcal{I}:m_R\le C_1L\,E_R\}$ satisfies $|\mathcal{S}|\ge\frac12\log4$.

Let $R\in\mathcal{S}$ and $x\in B_R$. We apply Lemma~\ref{lem:pointwise} with $\eta=h$, and use the definition of $\mathcal{S}$, Lemma~\ref{lem:larger}\ref{it:l3} and $h\le E_R$. This gives
\[
 \frac{g_R(x)}{E_R}\le C\,L\min\Bigl\{L,\frac1{\omega_R(x)}\Bigr\}+C\,L .
\]
Now let $x\in\C$ be fixed, and put $\sigma:=|x-a|$. For $R\in\mathcal{I}$ with $R>\sigma$ we have $1/\omega_R(x)=R/(R-\sigma)\le1/\tau$, where $\tau:=(R-\sigma)/(4\Lambda r)\in(0,1]$, and $R^{-1}dR\le4\,d\tau$. Therefore
\begin{equation}\label{eq:fixedx}
 \int_{\{R\in\mathcal{S}:\,R>\sigma\}}\frac{g_R(x)}{E_R}\,\frac{dR}R\le C\,L\int_0^1\min\Bigl\{L,\frac1\tau\Bigr\}d\tau+C\,L=C\,L(1+\log L)+C\,L\le C\,L\log L .
\end{equation}
The function $(R,\zeta)\mapsto U_R(\zeta)$ is continuous, and $U_R(\zeta)\le Kg_R(Z(\zeta))$ if $|Z(\zeta)-a|<R$ and $U_R(\zeta)=0$ otherwise. Hence, by Fubini's theorem and \eqref{eq:fixedx} with $x=Z(\zeta)$,
\[
 \int_{\mathcal{S}}\Bigl(\frac1{E_R}\int_\D U_R\dA\Bigr)\frac{dR}R\le K\int_\D\int_{\{R\in\mathcal{S}:\,R>|Z(\zeta)-a|\}}\frac{g_R(Z(\zeta))}{E_R}\,\frac{dR}R\dA(\zeta)\le C\,L\log L .
\]
Since $|\mathcal{S}|\ge\frac12\log4$, the lemma follows.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:tangential}]
Let $c\in(0,1/8]$ and $t:=c\,L^{-1}(\log L)^{-1/2}$. Then $t\le c\le1/8$.

\smallskip
\noindent\textbf{Case 1.} $4\Lambda r>R_0$. By \eqref{eq:mu}, $\mu(t)\le t\le c$, and this is at most $r/2$ if $c\le R_0/(8\Lambda)$.

\smallskip
\noindent\textbf{Case 2.} $4\Lambda r\le R_0$. Let $R$ be as in Lemma~\ref{lem:average}. We claim that $\mu(t)<8\Lambda r$ if $c$ is small enough. Suppose that $\mu(t)\ge8\Lambda r$. Then $M_t(V_R)\ge\log(8\Lambda r/R)\ge\log2$. By Lemma~\ref{lem:larger}\ref{it:l2}, $M_t(U_R)\ge U_R(0)\ge E_R/4$. By Lemma~\ref{lem:UV} and Lemma~\ref{lem:size}\ref{it:s2}, $\sup_\D V_R\le\log(1/R)\le\log(1/r)\le CL$. Hence, by Lemma~\ref{lem:ACF},
\[
 \frac{\log2}4\,E_R\le M_t(U_R)M_t(V_R)\le C\,t^2\,(E_R\,L\log L)\,L=C\,c^2E_R ,
\]
which is a contradiction if $c$ is small enough. This proves the claim. Now the Schwarz lemma, applied to the function $\zeta\mapsto(Z(t\zeta)-a)/(8\Lambda r)$ on $\D$, gives $\mu(t/(16\Lambda))\le r/2$.

\smallskip
Choose $c$ such that both cases apply. Then the proposition holds with $c_*:=c/(16\Lambda)$. The last assertion follows from the Schwarz lemma.
\end{proof}

\section{The transverse component}\label{sec:transverse}

In this section we prove the following estimate.

\begin{proposition}\label{prop:transverse}
There exists a constant $C$ such that for every $q=(a,u+iv)\in\mathcal{U}$ and every $f=(Z,W)\in\Fq$
\[
 |W'(0)-P_r'(a)Z'(0)|\le C\,h\,L\,(\log L)^{1/2}.
\]
\end{proposition}

We fix $q$ and $f$, and keep the notation $\mu$, $U_R$, $V_R$ and $t_*$ of Section~\ref{sec:tangential}. Put
\[
 N:=\frac{|W'(0)-P_r'(a)Z'(0)|}h .
\]
We have to show that $N\le C\,L(\log L)^{1/2}$.

\begin{lemma}\label{lem:jet}
There exist constants $c>0$ and $C$ such that for every $R\in(0,r]$ the function $H_R\circ f$, which is defined in a neighborhood of $0$, satisfies
\[
 |(H_R\circ f)(0)|\le C\,h\Bigl(1+\log\frac rR\Bigr),\qquad|(H_R\circ f)'(0)|\ge c\,h\,N-C\,\frac hR\,|Z'(0)| .
\]
\end{lemma}
\begin{proof}
Put $\xi(\zeta):=\xi_R(f(\zeta))$. Then $\xi(0)=(u-\gamma_R)/A_R(a)$. Since $|\xi|\le1/(4K)$ by Lemma~\ref{lem:barrier}, the first estimate follows from Lemma~\ref{lem:small}. Next,
\[
 \xi'(0)=\frac{W'(0)-P_R'(a)Z'(0)}{A_R(a)}-\frac{(u-\gamma_R)\,A_R'(a)\,Z'(0)}{A_R(a)^2}.
\]
By Lemma~\ref{lem:small}, $|W'(0)-P_R'(a)Z'(0)|\ge hN-C(h/R)|Z'(0)|$. Since $A_R'$ is bounded and $1+\log(r/R)\le1+\log(1/R)\le1/R$, the last term in the formula for $\xi'(0)$ is at most $C(h/R)|Z'(0)|$ in absolute value. Finally, $(H_R\circ f)'(0)=(1+2K\xi(0))\,\xi'(0)$ and $|1+2K\xi(0)|\ge1/2$.
\end{proof}

\begin{lemma}\label{lem:fourier}
Let $s>0$ and let $H$ be a continuous function on $\{|\zeta|\le s\}$ that is holomorphic for $|\zeta|<s$. Then
\[
 s\,|H'(0)|\le4\avg_{|\zeta|=s}\max\{\re H,0\}+2\,|H(0)| .
\]
\end{lemma}
\begin{proof}
Comparing Fourier coefficients, we get $s|H'(0)|\le2\avg_{|\zeta|=s}|\re H|$. Moreover, $|\re H|=2\max\{\re H,0\}-\re H$, and the mean of $\re H$ over the circle is $\re H(0)$.
\end{proof}

The next lemma contains the first bounds for $N$. They follow from a comparison with the graph of $P_r$.

\begin{lemma}\label{lem:exit}
There exist constants $C$ and $C_2\ge1$ such that the following hold:
\begin{enumerate}
\item\label{it:e1} if $\mu(1/8)\le r/2$, then $N\le C\,L$;
\item\label{it:e2} if $t\in(0,1/8]$ and $\mu(t)=r/2$, then $Nt\le C\,L$ and
\[
 Nt\le C_2\Bigl(1+\log\frac r{\mu(t/2)}\Bigr).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Let $t\in(0,1/8]$ be such that $\mu(t)\le r/2$. Then $t|Z'(0)|\le r/2$ by the Schwarz lemma, and $H_r\circ f$ is holomorphic in a neighborhood of $\{|\zeta|\le t\}$. By Lemma~\ref{lem:UV}, $\max\{\re(H_r\circ f),0\}=U_r\le Kg_r(Z)$ on this disc. Therefore Lemma~\ref{lem:jet} with $R=r$ and Lemma~\ref{lem:fourier} give
\begin{equation}\label{eq:exit}
 c\,h\,N\,t\le C\,\frac hr\,t|Z'(0)|+4\avg_{|\zeta|=t}U_r+C\,h\le C\,h+C\avg_{|\zeta|=t}g_r(Z(\zeta)).
\end{equation}
By Lemma~\ref{lem:size}\ref{it:s3}, the right-hand side is at most $C\,h\,L$. Hence $Nt\le CL$. With $t=1/8$ this proves \ref{it:e1}, and it proves the first assertion in \ref{it:e2}.

Now suppose that $\mu(t)=r/2$. Then $Z$ is not constant and $\mu(t/2)>0$. Let $y\in B_r$. For $|\zeta|\le t$ we have $|Z(\zeta)-y|\le\frac32r$. Hence $\phi(\zeta):=\log(2r/|Z(\zeta)-y|)$ is a positive superharmonic function near $\{|\zeta|\le t\}$. There is a point $\zeta_0$ with $|\zeta_0|\le t/2$ and $|Z(\zeta_0)-y|\ge\frac12\mu(t/2)$. In fact, if this is not true for $\zeta_0=0$, then $|a-y|<\frac12\mu(t/2)$, and we can take for $\zeta_0$ a point where $|Z-a|$ attains its maximum over $\{|\zeta|\le t/2\}$. The function $\phi$ is at least the Poisson integral of its boundary values on $|\zeta|=t$; this follows from the minimum principle for the functions $\min\{\phi,k\}$, $k\ge1$, and monotone convergence. At $\zeta_0$ the Poisson kernel, with respect to normalized arc length, is at least $1/3$. Therefore
\[
 \avg_{|\zeta|=t}\log\frac{2r}{|Z(\zeta)-y|}\le3\,\phi(\zeta_0)\le3\log\frac{4r}{\mu(t/2)} .
\]
By the proof of Lemma~\ref{lem:pointwise}, the Green function of $B_r$ satisfies $G_r(x,y)\le\frac1{2\pi}\log(2r/|x-y|)$. Since $g_r(x)\le\int_{B_r}G_r(x,y)|\nu_r(y)|\dA(y)$, we obtain from Fubini's theorem and Lemma~\ref{lem:flux}\ref{it:f1}
\[
 \avg_{|\zeta|=t}g_r(Z(\zeta))\le C\log\frac{4r}{\mu(t/2)}\int_{B_r}|\nu_r|\dA\le C\,h\,\Bigl(1+\log\frac r{\mu(t/2)}\Bigr).
\]
Together with \eqref{eq:exit} this completes the proof.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:transverse}]
If $\mu(1/8)\le r/2$, then the proposition follows from Lemma~\ref{lem:exit}\ref{it:e1}. Suppose that $\mu(1/8)>r/2$. By Proposition~\ref{prop:tangential}, $\mu(t_*)\le r/2$. Since $\mu$ is continuous, there is $t\in[t_*,1/8]$ with $\mu(t)=r/2$.

Let $\vartheta\in(0,1/C_2]$ and $N_0\ge1$ be constants to be chosen below, where $C_2$ is as in Lemma~\ref{lem:exit}. We choose $\vartheta$ first, and then $N_0$ depending on $\vartheta$.

\smallskip
\noindent\textbf{Case 1.} $Nt\le N_0$. Then $N\le N_0/t_*=(N_0/c_*)\,L(\log L)^{1/2}$, as required.

\smallskip
\noindent\textbf{Case 2.} $Nt>N_0$. We shall show that $N\le CL$. First we choose a radius that is smaller than $r$. By Lemma~\ref{lem:exit}\ref{it:e2}, $\mu(t/2)\le r\exp(1-Nt/C_2)$. Since $\vartheta\le1/C_2$, the right-hand side is less than $r\exp(-\vartheta Nt/2)$ if $N_0>2C_2$. On the other hand, $\mu(t)=r/2>r\exp(-\vartheta Nt)$ if $\vartheta N_0>\log2$. Hence, if $N_0$ is large enough, then by continuity there is $\tau\in(t/2,t)$ with
\[
 \mu(\tau)=R:=r\,e^{-\vartheta N\tau}.
\]
Since $Z$ is not constant, $|Z-a|<R$ for $|\zeta|<\tau$. Therefore $H_R\circ f$ is holomorphic for $|\zeta|<\tau$ and continuous for $|\zeta|\le\tau$. By Lemma~\ref{lem:barrier}, $\re(H_R\circ f)\le0$ at the points with $|Z-a|=R$. Hence $\max\{\re(H_R\circ f),0\}=U_R$ on $|\zeta|=\tau$. By the Schwarz lemma, $\tau|Z'(0)|\le R$. Since $\log(r/R)=\vartheta N\tau$, Lemma~\ref{lem:jet} and Lemma~\ref{lem:fourier} give
\[
 c\,h\,N\tau-C\,h\le\tau\,|(H_R\circ f)'(0)|\le4M_\tau(U_R)+C'h\,(1+\vartheta N\tau).
\]
We choose $\vartheta$ such that $C'\vartheta\le c/2$. Then $4M_t(U_R)\ge\frac c2hN\tau-(C+C')h$. Since $\tau>t/2$, it follows that
\begin{equation}\label{eq:lowU}
 M_t(U_R)\ge c\,h\,Nt
\end{equation}
if $N_0$ is large enough; here the constant $c$ is smaller than before. Moreover,
\begin{equation}\label{eq:lowV}
 M_t(V_R)=\log\frac{\mu(t)}R=\log\frac r{2R}=\vartheta N\tau-\log2\ge c\,Nt
\end{equation}
if $N_0$ is large enough.

We now bound $U_R$ and $V_R$ from above. By Lemma~\ref{lem:UV} and Lemma~\ref{lem:size}\ref{it:s3}, $\sup_\D U_R\le C\,h\,L$, since $R\le r$. By Lemma~\ref{lem:UV}, Lemma~\ref{lem:size}\ref{it:s2} and Lemma~\ref{lem:exit}\ref{it:e2},
\[
 \sup_\D V_R\le\log\frac1R=\log\frac1r+\vartheta N\tau\le C\,L .
\]
Since $t\le1/8$, Lemma~\ref{lem:ACF} together with \eqref{eq:lowU} and \eqref{eq:lowV} gives
\[
 c\,h\,(Nt)^2\le M_t(U_R)M_t(V_R)\le C\,t^2\,(h\,L)\,L .
\]
Hence $N\le C\,L$. This completes the proof.
\end{proof}

\section{Proofs of the theorems}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:metric}]
We use the coordinates of Subsection~\ref{ss:coord}. In particular, $p=0$. By part (1) of Lemma~\ref{lem:schwarz} there exist $s_0\in(0,1)$ and a neighborhood $U$ of $0$ such that $U\cap\Om\subset\mathcal{U}$ and the following holds: if $f\in\mathcal{O}(\D,\Om)$ and $f(0)\in U$, then $f(s_0\zeta)\in \mathcal{N}_1$ for all $\zeta\in\D$. Let $h$ be the function of Lemma~\ref{lem:depth}. Then $0<h<e^{-2}$ on $U\cap\Om$. We may assume that $U\subset\{|q|<\varrho_0\}$. Then \ref{it:hsize} follows from \eqref{eq:depthdist} and Lemma~\ref{lem:size}\ref{it:s1}.

To prove \ref{it:hder}, let $q\in U\cap\Om$ and $X\in\C^2$. Let $f\in\mathcal{O}(\D,\Om)$ and $\alpha>0$ be such that $f(0)=q$ and $\alpha f'(0)=X$. Then $\widetilde f(\zeta):=f(s_0\zeta)$ belongs to $\Fq$. Write $\widetilde f=(Z,W)$. By Lemma~\ref{lem:derivative}, Proposition~\ref{prop:transverse} and Proposition~\ref{prop:tangential},
\[
 |dh_q(\widetilde f'(0))|\le C\Bigl(|W'(0)-P_r'(a)Z'(0)|+\frac hr|Z'(0)|\Bigr)\le C\Bigl(h\,L(\log L)^{1/2}+\frac h{2t_*}\Bigr)\le C\,h\,L(\log L)^{1/2}.
\]
Since $X=(\alpha/s_0)\widetilde f'(0)$, we get $|dh_q(X)|\le(C\alpha/s_0)\,h\,L(\log L)^{1/2}$. Taking the infimum over $\alpha$, we obtain \ref{it:hder}.
\end{proof}

Let $U$ and $h$ be as in Theorem~\ref{thm:metric}, and put
\begin{equation}\label{eq:Psi}
 \Psi:=\Bigl(\log\log\frac eh\Bigr)^{1/2}\quad\text{on }U\cap\Om .
\end{equation}
With $L=\log(e/h)$ we have $d\Psi=-dh/(2hL(\log L)^{1/2})$. Hence Theorem~\ref{thm:metric}\ref{it:hder} gives
\begin{equation}\label{eq:dPsi}
 |d\Psi_q(X)|\le C\,\kappa_\Om(q;X),\qquad q\in U\cap\Om,\ X\in\C^2 .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Assume, to get a contradiction, that $(q_j)$ is a $\kob_\Om$-Cauchy sequence in $\Om$ that converges to $p$. Let $U$ and $h$ be as in Theorem~\ref{thm:metric}, let $\Psi$ be as in \eqref{eq:Psi}, and choose $s>0$ such that the ball with center $p$ and radius $2s$ is contained in $U$. Let $\mathsf{d}:=\diam\Om$ and choose $\eps>0$ with $\mathsf{d}\,\eps<s$. There is $j_0$ such that $|q_{j_0}-p|<s$ and $\kob_\Om(q_{j_0},q_j)<\eps$ for all $j\ge j_0$. Let $j\ge j_0$. By Result~\ref{res:Royden} there is a piecewise $C^1$ curve in $\Om$ from $q_{j_0}$ to $q_j$ of $\kappa_\Om$-length less than $\eps$. By Lemma~\ref{lem:schwarz}(3) its Euclidean length is less than $s$, and so the curve is contained in $U\cap\Om$. Integrating \eqref{eq:dPsi} along the curve, we get $|\Psi(q_j)-\Psi(q_{j_0})|\le C\eps$ for all $j\ge j_0$. On the other hand, $h(q_j)\le C\dOm(q_j)\to0$ by Theorem~\ref{thm:metric}\ref{it:hsize}, and hence $\Psi(q_j)\to\infty$, which is a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $(q_j)$ be a $\kob_\Om$-Cauchy sequence in $\Om$. By Lemma~\ref{lem:schwarz}(3) it is a Cauchy sequence in the Euclidean metric, and therefore it converges to a point $q_\infty\in\overline\Om$. Since $\partial\Om$ is $C^\infty$-smooth and pseudoconvex near each of its points, $q_\infty\in\Om$ by Theorem~\ref{thm:local}. Let $B\subset\Om$ be a Euclidean ball with center $q_\infty$. Then $\kob_\Om(q_j,q_\infty)\le\kob_B(q_j,q_\infty)\to0$. Hence $\Om$ is Kobayashi complete.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:distance}]
By compactness of $\partial\Om$ there are finitely many points of $\partial\Om$ with neighborhoods $\mathcal{V}_1,\dots,\mathcal{V}_l$ and functions $h_1,\dots,h_l$ as in Theorem~\ref{thm:metric}, and a number $\eps_1\in(0,e^{-e})$, such that every subset of $\C^2$ of diameter at most $\eps_1$ that contains a point $x\in\Om$ with $\dOm(x)\le\eps_1$ is contained in one of the sets $\mathcal{V}_i$. Let $\Psi_i$ be the function \eqref{eq:Psi} defined with $h_i$, and for $0<\dOm(x)<e^{-e}$ put
\[
 \Psi_0(x):=\Bigl(\log\log\frac1{\dOm(x)}\Bigr)^{1/2}.
\]
We first show that
\begin{equation}\label{eq:compare}
 |\Psi_i(x)-\Psi_0(x)|\le C\qquad\text{if }x\in \mathcal{V}_i\cap\Om\text{ and }\dOm(x)<e^{-e}.
\end{equation}
Put $L_i:=\log(e/h_i(x))$ and $\ell:=\log(1/\dOm(x))$. By Theorem~\ref{thm:metric}\ref{it:hsize}, $\ell\le L_i+C$ and $L_i\le\ell+\log L_i+C\le\ell+\frac12L_i+C$. Since $L_i\ge3$ and $\ell\ge e$, we have $L_i\asymp\ell$, and so $|\log L_i-\log\ell|\le C$. Now \eqref{eq:compare} follows from the inequality $|\sqrt x-\sqrt y|\le\sqrt{|x-y|}$, $x,y\ge0$.

Let $\mathsf{d}:=\diam\Om$ and $\eps:=\eps_1/\mathsf{d}$. Let $q\in\Om$. If $\dOm(q)\ge\eps_1$, then $\Psi_0(q)$ is bounded and there is nothing to prove. Suppose that $\dOm(q)<\eps_1$. Let $\sigma:[0,1]\to\Om$ be a piecewise $C^1$ curve from $o$ to $q$ of $\kappa_\Om$-length at most $\kob_\Om(o,q)+1$. Put $t_0:=\sup\{t\in[0,1]:\dOm(\sigma(t))\ge\eps_1\}$, and $t_0:=0$ if this set is empty. Then $\dOm(\sigma(t))\le\eps_1$ for $t\in[t_0,1]$, and $\Psi_0(\sigma(t_0))\le C$, where $C$ may depend on $o$. Divide $[t_0,1]$ into $l_0\le\eps^{-1}(\kob_\Om(o,q)+1)+1$ intervals such that the restriction of $\sigma$ to each of them has $\kappa_\Om$-length at most $\eps$. By Lemma~\ref{lem:schwarz}(3), the image of each of these intervals has diameter at most $\eps_1$. Hence it is contained in one of the sets $\mathcal{V}_i$, and $\Psi_i$ varies by at most $C\eps$ along it by \eqref{eq:dPsi}. By \eqref{eq:compare}, the values of $\Psi_0\circ\sigma$ at the endpoints of each interval differ by at most $C$. Therefore
\[
 \Psi_0(q)\le\Psi_0(\sigma(t_0))+C\,l_0\le C\,\kob_\Om(o,q)+C .
\]
This completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:normal}]
Since $\partial\Om$ is compact, it suffices to prove the estimate for the points $q\in\Om$ in a neighborhood of a given point $p\in\partial\Om$, with constants depending on $p$ and $M$. We use the coordinates of Subsection~\ref{ss:coord}. By Lemma~\ref{lem:bishop}\ref{it:b3} we may assume, in addition to the choices made in Section~\ref{sec:graphs}, that $|P_R'|\le1/(8M)$ on $\cB_R$ for all admissible $(a,v,R)$. Then the objects fixed in Sections~\ref{sec:graphs}--\ref{sec:depth}, the function $h$ and the constants depend also on $M$.

Let $q$ be a point of $\Om$ close to $0$ and let $X=(X_1,X_2)\in\C^2$ satisfy $|X|\le M|\langle X,n(q)\rangle|$. Since $n(q)\to(0,1)$ as $q\to0$, we have $|n(q)-(0,1)|\le1/(2M)$ if $q$ is close enough to $0$. Then
\[
 |X_2|\ge|\langle X,n(q)\rangle|-\frac{|X|}{2M}\ge\frac{|X|}{2M},\qquad|X_2-P_r'(a)X_1|\ge\frac{|X|}{2M}-\frac{|X|}{8M}\ge\frac{|X|}{4M}.
\]
Let $s_0$ be as in the proof of Theorem~\ref{thm:metric}. If $f\in\mathcal{O}(\D,\Om)$, $f(0)=q$ and $\alpha f'(0)=X$ with $\alpha>0$, then we apply Proposition~\ref{prop:transverse} to $\zeta\mapsto f(s_0\zeta)$ and obtain
\[
 \frac{|X|}{4M}\le|X_2-P_r'(a)X_1|\le\frac{C\alpha}{s_0}\,h\,L\,(\log L)^{1/2}.
\]
Taking the infimum over $\alpha$, we get $|X|\le C\,h\,L(\log L)^{1/2}\,\kappa_\Om(q;X)$. Put
\[
 \phi(x):=x\,\log\frac ex\,\Bigl(\log\log\frac ex\Bigr)^{1/2},\qquad0<x<e^{-2}.
\]
The function $\phi$ is increasing, and $h\le d(q)\le2\dOm(q)$. Hence, if $\dOm(q)$ is small enough, then
\[
 h\,L\,(\log L)^{1/2}=\phi(h)\le\phi(2\dOm(q))\le C\,\dOm(q)\,\log\frac1{\dOm(q)}\Bigl(\log\log\frac1{\dOm(q)}\Bigr)^{1/2},
\]
and the theorem follows.
\end{proof}

\section{Examples and remarks}\label{sec:remarks}

\subsection{Two examples}
In the following two cases the quantities of Sections~\ref{sec:graphs}--\ref{sec:depth} can be computed.

\begin{example}
Suppose that $F\equiv0$ near the origin, i.e., $\partial\Om$ coincides with a real hyperplane near $p$. Then $P_R\equiv iv$, and $g_R$, $m_R$ and $D_R$ vanish. Hence $h(q)=d(q)=-u$, and $r$ is determined by $\chi(r)=-u$. In this case $r>R_0/2$, and only Case~1 of the proof of Proposition~\ref{prop:tangential} occurs.
\end{example}

\begin{example}\label{ex:rigid}
Suppose that $F(z,y)=-\phi(z)$, where $\phi$ is a smooth subharmonic function. Then $\lambda_R=\Delta\phi$, and $g_R$ is the difference of the harmonic function on $B_R$ with boundary values $\phi|_{\partial B_R}$ and $\phi$. Therefore
\[
 D_R=\frac1{2\pi}\int_{B_R}\log\frac R{|z-a|}\,\Delta\phi(z)\dA(z),\qquad\partial_RD_R=\frac{m_R}{2\pi R},
\]
and Lemma~\ref{lem:radial}\ref{it:r1} is an identity with the constant $1/(2\pi)$. For $\phi(z)=|z|^2$ we get $D_R=R^2$ and $m_R=4\pi R^2$. Hence $d(q)=(1+4\pi)r^2$ and $h(q)=4\pi r^2$ for $q$ close to $0$. In particular $r$ is comparable to $\dOm(q)^{1/2}$, which is the expected size of $\Om$ in the complex tangential direction near a strongly pseudoconvex point.
\end{example}

\subsection{The role of the dimension}
The assumption that $\Om\subset\C^2$ is used in the construction of the attached graphs and in the estimates of Sections~\ref{sec:gap} and \ref{sec:variation}. The base $B_R$ of a graph is a disc in $\C$, so that the boundary condition \eqref{eq:attach} is a single scalar equation on a circle that can be solved for every $F$. The Green function of the disc then represents the gap on all of $B_R$. If $\Om\subset\C^n$ with $n\ge3$, then the base would be a ball in $\C^{n-1}$, and a real-valued function on the boundary of a ball is in general not the real part of the boundary values of a holomorphic function. One could consider graphs over a disc in a complex line, but the projection to $\C^{n-1}$ of a holomorphic disc in $\Om$ is in general not contained in a line. By \cite[Theorem~1.3]{Edi2}, Theorem~\ref{thm:main} is not true for $n=3$.

\subsection{Compactness of the \texorpdfstring{$\overline\partial$}{d-bar}-Neumann operator in dimension three}
We now prove Proposition~\ref{prop:C3}. The idea is to add to the defining function of Edigarian's domain a function that is flat at one point and strictly plurisubharmonic elsewhere. If this function is small enough, then the discs that show that Edigarian's domain is not complete remain in the new domain.

\begin{proof}[Proof of Proposition~\ref{prop:C3}]
We write the points of $\C^3$ as $(z,w)$ with $z\in\C^2$ and $w\in\C$, and put $P:=(0,1)$. By \cite[Theorem~1.3]{Edi2} and its proof, there is a plurisubharmonic function $\varrho\in C^\infty(\C^2)$ such that $\Om:=\{|w|^2+\varrho(z)<1\}$ is a bounded domain, $d(|w|^2+\varrho)\ne0$ on $\partial\Om$, and there is a $\kob_\Om$-Cauchy sequence $(q_j)_{j\ge1}$ that converges to $P\in\partial\Om$. In particular, $\varrho(0)=0$.

By passing to a subsequence we may assume that $\kob_\Om(q_j,q_{j+1})<4^{-j}$. By the definition of $\kob_\Om$, for each $j$ there are finitely many points $q_j=x_{j,0},x_{j,1},\dots,x_{j,l_j}=q_{j+1}$ of $\Om$, maps $f_{j,i}\in\mathcal{O}(\D,\Om)$ and points $\zeta_{j,i}\in\D$, $1\le i\le l_j$, such that
\[
 f_{j,i}(0)=x_{j,i-1},\qquad f_{j,i}(\zeta_{j,i})=x_{j,i},\qquad\sum_{i=1}^{l_j}\tanh^{-1}|\zeta_{j,i}|<4^{-j}.
\]
Let $\mathcal{K}_j$ be the union of the sets $f_{j,i}(\{|\zeta|\le2^{-j}\})$, $1\le i\le l_j$. This is a compact subset of $\Om$, and by Lemma~\ref{lem:schwarz} it is contained in the ball with center $q_j$ and radius $\mathsf{d}\,(4^{-j}+2^{-j})$, where $\mathsf{d}:=\diam\Om$. Hence
\[
 s_j:=\max\{|z|:(z,w)\in\mathcal{K}_j\}\to0,\qquad\eta_j:=\min\{1-|w|^2-\varrho(z):(z,w)\in\mathcal{K}_j\}>0 .
\]
Since $s_j\to0$, there is a function $\phi\in C^\infty([0,\infty))$ with $\phi(0)=0$, $\phi'>0$ and $\phi''>0$ on $(0,\infty)$, and $\phi(s_j^2)<\eta_j$ for all $j$. In fact, for $x>0$ put $\omega(x):=\min(\{1\}\cup\{\eta_j:s_j^2\ge x\})$. Since $s_j\to0$, the minimum is taken over a finite set, and so $\omega$ is positive and nondecreasing on $(0,\infty)$. Choose $b\in C^\infty([0,\infty))$ that is flat at $0$, positive on $(0,\infty)$ and satisfies $x^2\max_{[0,x]}b<\omega(x)$ for $0<x\le\max_js_j^2$. Then $\phi(x):=\int_0^x(x-y)\,b(y)\,dy$ has the required properties, since $\phi(s_j^2)<\omega(s_j^2)\le\eta_j$ if $s_j>0$, and $\phi(0)=0<\eta_j$. Put $\theta(z):=\phi(|z|^2)$. Multiplying $\phi$ by a small positive constant, we may assume that $\theta$ and $d\theta$ are as small as we like on the compact set $\mathcal{Z}:=\overline{\{\varrho<1\}}\subset\C^2$. Let
\[
 \widetilde r(z,w):=|w|^2+\varrho(z)+\theta(z)-1 .
\]

Since $\phi(s_j^2)<\eta_j$ and $\phi$ is increasing, $\widetilde r<0$ on $\mathcal{K}_j$ for each $j$. Each of the sets $f_{j,i}(\{|\zeta|\le2^{-j}\})$ is connected and contains $x_{j,i-1}$ and $x_{j,i}$, since $|\zeta_{j,i}|<4^{-j}$. Hence all the points $x_{j,i}$ belong to the same connected component $\widetilde\Om$ of $\{\widetilde r<0\}$, and $\zeta\mapsto f_{j,i}(2^{-j}\zeta)$ maps $\D$ into $\widetilde\Om$. Since $2^j|\zeta_{j,i}|\le2^{-j}\le1/2$, we get
\[
 \kob_{\widetilde\Om}(q_j,q_{j+1})\le\sum_{i=1}^{l_j}\tanh^{-1}\bigl(2^j|\zeta_{j,i}|\bigr)\le2^{j+1}\sum_{i=1}^{l_j}|\zeta_{j,i}|\le2^{1-j}.
\]
Therefore $(q_j)$ is a $\kob_{\widetilde\Om}$-Cauchy sequence. It converges to $P$, and $P\in\partial\widetilde\Om$ because $\widetilde r(P)=0$. Hence $\widetilde\Om$ is not Kobayashi complete.

Since $\theta\ge0$, we have $\widetilde\Om\subset\Om$, and $\widetilde\Om$ is bounded. We claim that $d\widetilde r\ne0$ on $\partial\widetilde\Om$. This is clear at the points with $w\ne0$. Let $(z,0)\in\partial\widetilde\Om$. Then $z\in\mathcal{Z}$ and $\varrho(z)=1-\theta(z)$. If $z'\in\mathcal{Z}$ and $\varrho(z')=1$, then $(z',0)\in\partial\Om$, and so $d\varrho(z')\ne0$. By compactness there is $\eps>0$ such that $|d\varrho|\ge\eps$ on $\{z'\in\mathcal{Z}:\varrho(z')\ge1-\eps\}$. If $\theta<\eps$ and $|d\theta|<\eps$ on $\mathcal{Z}$, then $d(\varrho+\theta)(z)\ne0$. This proves the claim. Hence $\widetilde\Om$ is a bounded domain with $C^\infty$-smooth boundary, and it is pseudoconvex because $\widetilde r$ is plurisubharmonic.

It remains to show that $N_1$ is compact. The Levi form of $\theta$ at $z\ne0$ is at least $\phi'(|z|^2)|X|^2$ for $X\in\C^2$. Hence $\widetilde r$ is strictly plurisubharmonic at the points with $z\ne0$, and $\partial\widetilde\Om$ is strongly pseudoconvex there; in particular, these are points of finite type. Since $\varrho(0)+\theta(0)=0$, the remaining boundary points are contained in the circle $\{(0,w):|w|=1\}$, whose two-dimensional Hausdorff measure is zero. By the results of Boas \cite{Boa} and Sibony \cite{Sib}, $\partial\widetilde\Om$ satisfies Catlin's property (P), and therefore $N_1$ is compact by Catlin's theorem \cite{Cat84}. This completes the proof.
\end{proof}

\subsection{Regularity of the boundary}
The proofs of Theorems~\ref{thm:main}, \ref{thm:local}, \ref{thm:metric} and \ref{thm:normal} and of Corollary~\ref{cor:distance} use only finitely many derivatives of $F$. Hence these results hold for boundaries of class $C^k$ with $k$ sufficiently large. We have not tried to find the smallest value of $k$.

\end{document}